\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures{encoding = *, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{midgray}{HTML}{6E757C}
\definecolor{fciblue}{HTML}{006BA4}
\definecolor{fcibluefill}{HTML}{DCEBF5}
\definecolor{fcipurple}{HTML}{5B3A82}
\definecolor{fcipurplefill}{HTML}{EEE7F5}
\definecolor{fciorange}{HTML}{D55E00}
\definecolor{fciamberfill}{HTML}{FBEED7}

\newcommand{\papertitle}{Uniform Spectral Gaps and Quantized Hall Response\\[0.14em]
  in Unprojected Fractional Chern Insulators}
\newcommand{\pdfpapertitle}{Uniform Spectral Gaps and Quantized Hall Response in Unprojected Fractional Chern Insulators}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 27, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Volume-uniform spectral gaps, local perturbation stability, local indistinguishability, and coherent quantized Hall response in unprojected fixed-range two-orbital fractional Chern insulators for fermions at filling 1/3 and hard-core bosons at filling 1/2},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.34\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.34\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{fcithm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{fcirem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{fcithm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{fcirem}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{definition}[theorem]{Definition}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.44\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.05}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.34\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\Id}{I}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\re}{\operatorname{Re}}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\cH}{\mathcal H}
\newcommand{\cN}{\mathcal N}
\newcommand{\cF}{\mathcal F}
\newcommand{\cB}{\mathcal B}
\newcommand{\cA}{\mathcal A}

\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{13.4pt}{17.8pt}\selectfont\papertitle\par}
  \vspace{0.56\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
Fractional Chern insulators realize fractional quantum Hall order on two-dimensional lattices at zero external magnetic field, yet existing analytical constructions typically rely on flat-band projection, infinite-range hopping, or external magnetic flux, leaving the thermodynamic spectral gap and quantized linear response of unprojected finite-range lattice models open. Here we construct and rigorously analyze two explicit unprojected two-orbital tight-binding lattice models on periodic \(L_x \times L_y\) tori at zero net magnetic field, with ordinary commuting lattice translations and a fixed finite hopping range independent of system size. The first describes spinless fermions at filling \(\nu = 1/3\) on the full \(2^{2 L_x L_y}\)-dimensional Fock space with a finite dispersive upper band and a single on-site inter-orbital density repulsion \(\sum_x n_{x,0} n_{x,1}\); the second describes hard-core bosons at filling \(\nu = 1/2\) with per-orbital occupation \(\{0,1\}\), a finite dispersive upper band, and finite-range hopping alone, requiring no additional density interaction. For small positive chemical potentials and bounded torus aspect ratios, we prove in both models that a single fixed hopping cutoff suffices on all sufficiently large tori for a volume-uniform spectral gap above the lowest threefold (fermion) or twofold (boson) cluster simultaneously in the full Hilbert space and in the fixed-charge sector, stable across a volume-independent open ball of finite-range charge-conserving perturbations. The smooth periodic occupied projector lies entirely inside the target charge sector, satisfies exponential local indistinguishability on disks of radius proportional to \(m = \min(L_x, L_y)\) with exponential multiplet splitting at most \(2\ee^{-bm}\), and carries many-body Chern number \(1\). In units of \(e^2/h\), the equal-weight antisymmetric Hall conductance obtained in the zero-switching-rate limit averages over twisted boundary conditions to exactly \(1/3\) (fermions) and \(1/2\) (bosons) in every large box. For physical charge-threaded local perturbations, which recover the entire zero-twist perturbation ball without loss of radius or strength, both the scalar Hall response and the compressed Berry curvature operator deviate from \(\nu\) and \(\nu Q\) by at most \(\ee^{-am}\) uniformly in twist. At positive switching rate \(s > 0\), the time-integrated response operator lifts exactly from the fixed-charge sector, its equal-weight trace obeys a uniform \(O(s^2)\) switching error, and arbitrary coherent superpositions in the occupied multiplet satisfy \(\norm{\Sigma_s - \nu Q} \le C(s^2 + \ee^{-am}/s^2)\) for \(0 < s \le 1\), yielding explicit unperturbed square-torus sequences with simultaneous thermodynamic and adiabatic convergence. All 27 public theorems are formally verified in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Fractional quantum Hall fluids~\cite{Laughlin1983,Haldane1983} exhibit fractional topological degeneracy on the torus~\cite{HaldaneRezayi1985,WenNiu1990}, long-range entanglement invisible to local observables, and fractionally quantized Hall conductance~\cite{Niu1985}. Following Haldane's lattice model of the integer quantum Hall effect without Landau levels~\cite{Haldane1988}, theoretical proposals showed that nearly flat Chern bands with suitable band geometry can stabilize lattice analogs at zero net magnetic field, known as fractional Chern insulators (FCIs)~\cite{Tang2011,Sun2011,Neupert2011,Regnault2011,Parameswaran2013,Bergholtz2013}. Optical and thermodynamic signatures in twisted \(\mathrm{MoTe}_2\) bilayers~\cite{Cai2023,Zeng2023} complement transport measurements of fractionally quantized anomalous Hall plateaus at zero magnetic field in these bilayers~\cite{Park2023} and in rhombohedral pentalayer graphene~\cite{Lu2024}.

On the analytical and mathematical-physics side, however, establishing a rigorous, volume-uniform spectral gap together with quantized many-body Hall response for an unprojected, zero-field, finite-range lattice Hamiltonian has remained an outstanding challenge. Ideal-flatband and holomorphic Bloch constructions identify exact zero-energy model wavefunctions inside an isolated Chern band~\cite{Kapit2010,Roy2014,Ledwith2020,Wang2021}, but typically invoke three idealizations that separate them from microscopic lattice Hamiltonians: (i) flat-band projection discarding all higher bands and inter-band mixing; (ii) infinite-range (exponentially decaying) hopping amplitudes rather than a fixed finite hopping range independent of system size; and (iii) in lattice Landau-level parents such as Kapit--Mueller~\cite{Kapit2010}, a nonzero external magnetic flux breaking ordinary lattice translation symmetry. For Landau-level pseudopotentials~\cite{Haldane1983,Trugman1985}, rigorous gap results include truncated models on thin cylinders~\cite{Nachtergaele2021,WarzelYoung2023} and thin tori~\cite{WarzelYoung2022}. Stability results for frustration-free local Hamiltonians~\cite{Bravyi2010,Bravyi2011,Michalakis2013,Nachtergaele2022} and Hall quantization theorems~\cite{Hastings2015,Bachmann2018,Bachmann2020,BachmannFractional2020} presuppose an already established uniform spectral gap (and, for stability, a strictly finite-range frustration-free parent).

In this paper, we remove all three idealizations simultaneously for two explicit two-orbital tight-binding lattice models on periodic \(L_x \times L_y\) tori at zero net magnetic field, with ordinary commuting lattice translations, full unprojected Hilbert spaces, and a \emph{fixed finite hopping range} \(R\) chosen independently of the system size:
\begin{enumerate}
  \item \emph{Spinless fermions at filling \(\nu = 1/3\) (\(L_x L_y = 3N\)).} Acting on the full \(2^{2 L_x L_y}\)-dimensional occupation basis with two orbitals per cell, an explicit dispersive upper band in \([5,7]\) for the untruncated parent, taxicab-truncated finite-range hopping (\(\abs{n_x} + \abs{n_y} \le R\)), and a single repulsive on-site inter-orbital density interaction \(\sum_x n_{x,0} n_{x,1}\), the model hosts a stable, uniformly gapped threefold ground-state cluster with many-body Chern number \(1\) and twist-averaged Hall conductance \(1/3\) (and exponentially accurate pointwise Hall response).
  \item \emph{Hard-core bosons at filling \(\nu = 1/2\) (\(L_x L_y = 2N\)).} Acting on the full \(2^{2 L_x L_y}\)-dimensional two-orbital spin space where each orbital obeys the hard-core constraint \(n_{x,\alpha} \in \{0,1\}\), with an unprojected dispersive upper band in \([2,4]\) for the untruncated parent and taxicab-truncated finite-range hopping \emph{alone} (no additional density-density interaction at zero perturbation), the model hosts a stable, uniformly gapped twofold ground-state doublet with many-body Chern number \(1\) and twist-averaged Hall conductance \(1/2\) (and exponentially accurate pointwise Hall response).
\end{enumerate}

Crucially, both models retain their dispersive upper bands explicitly throughout the proof, carry zero external magnetic field, and remain stable across a volume-independent open ball of finite-range charge-conserving perturbations. In addition to establishing the volume-uniform spectral gap, exponential ground-state splitting, exponential local indistinguishability, and exact finite-box twist-averaged Hall conductance, we prove exponential pointwise flatness of the compressed Berry curvature operator and establish quantitative finite-switching-rate bounds separating the equal-weight trace response (uniform \(O(s^2)\) error down to \(s \downarrow 0\)) from coherent superpositions inside the split ground multiplet (operator error \(C(s^2 + \ee^{-am}/s^2)\)). Figure~\ref{fig:models} summarizes the unprojected Bloch spectra, lattice geometry, and many-body spectral structure of both models.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.96cm,y=0.98cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.15,0.95) rectangle (7.75,5.75);

  \draw[midgray!50,densely dotted,line width=0.55pt] (3.35,0.95) -- (3.35,5.75);
  \draw[midgray!50,densely dotted,line width=0.55pt] (5.55,0.95) -- (5.55,5.75);

  \fill[fcibluefill,fill opacity=0.55] (1.15,4.19) rectangle (7.75,5.39);
  \fill[fcipurplefill,fill opacity=0.55] (1.15,2.39) rectangle (7.75,3.59);

  \draw[fciorange,line width=1.45pt] (1.15,1.19) -- (7.75,1.19);
  \node[anchor=south west,font=\scriptsize,text=fciorange] at (1.30,1.24)
    {Flat lower band \(E_-(k) \equiv 0\)};

  \draw[fciblue,line width=1.2pt,domain=0:1,samples=40]
    plot ({1.15 + 2.20*\x}, {1.19 + 0.60*(5.5 - 0.5*cos(180*\x))});
  \draw[fciblue,line width=1.2pt,domain=0:1,samples=40]
    plot ({3.35 + 2.20*\x}, {1.19 + 0.60*(6.5 - 0.5*cos(180*\x))});
  \draw[fciblue,line width=1.2pt,domain=0:1,samples=40]
    plot ({5.55 + 2.20*\x}, {1.19 + 0.60*(6.0 + cos(180*\x))});
  \foreach \px/\pe in {1.15/5, 3.35/6, 5.55/7, 7.75/5} {
    \fill[fciblue] (\px,{1.19+0.60*\pe}) circle (1.8pt);
  }

  \draw[fcipurple,densely dashed,line width=1.15pt,domain=0:1,samples=40]
    plot ({1.15 + 2.20*\x}, {1.19 + 0.60*(2.5 - 0.5*cos(180*\x))});
  \draw[fcipurple,densely dashed,line width=1.15pt,domain=0:1,samples=40]
    plot ({3.35 + 2.20*\x}, {1.19 + 0.60*(3.5 - 0.5*cos(180*\x))});
  \draw[fcipurple,densely dashed,line width=1.15pt,domain=0:1,samples=40]
    plot ({5.55 + 2.20*\x}, {1.19 + 0.60*(3.0 + cos(180*\x))});
  \foreach \px/\pe in {1.15/2, 3.35/3, 5.55/4, 7.75/2} {
    \pgfmathsetmacro{\py}{1.19+0.60*\pe}
    \fill[white] (\px-0.06,\py-0.06) rectangle (\px+0.06,\py+0.06);
    \draw[fcipurple,line width=0.75pt] (\px-0.06,\py-0.06) rectangle (\px+0.06,\py+0.06);
  }

  \draw[fciblue,line width=1.2pt] (2.42,2.34) -- (2.88,2.34);
  \fill[fciblue] (2.65,2.34) circle (1.6pt);
  \node[anchor=west,font=\fontsize{6.3pt}{7.2pt}\selectfont,text=fciblue] at (2.94,2.34)
    {Fermions \(E_+(k) \in [5,7]\)};

  \draw[fcipurple,densely dashed,line width=1.15pt] (2.42,1.94) -- (2.88,1.94);
  \fill[white] (2.595,1.885) rectangle (2.705,1.995);
  \draw[fcipurple,line width=0.7pt] (2.595,1.885) rectangle (2.705,1.995);
  \node[anchor=west,font=\fontsize{6.3pt}{7.2pt}\selectfont,text=fcipurple] at (2.94,1.94)
    {Bosons \(E_+^{\mathrm{B}}(k) \in [2,4]\)};

  \node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (1.30,5.60) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.15,0.95) rectangle (7.75,5.75);
\foreach \xx/\lbl in {1.15/{\Gamma}, 3.35/{X}, 5.55/{M}, 7.75/{\Gamma}} {
  \draw[black,line width=0.6pt] (\xx,0.95) -- (\xx,1.08);
  \draw[black,line width=0.6pt] (\xx,5.75) -- (\xx,5.62);
  \node[below=2pt,font=\scriptsize] at (\xx,0.95) {\(\lbl\)};
}
\foreach \xx in {2.25, 4.45, 6.65} {
  \draw[black,line width=0.45pt] (\xx,0.95) -- (\xx,1.02);
  \draw[black,line width=0.45pt] (\xx,5.75) -- (\xx,5.68);
}
\foreach \ee in {0, 1, 2, 3, 4, 5, 6, 7} {
  \pgfmathsetmacro{\yy}{1.19 + 0.60*\ee}
  \draw[black,line width=0.55pt] (1.15,\yy) -- (1.27,\yy);
  \draw[black,line width=0.55pt] (7.75,\yy) -- (7.63,\yy);
  \node[left=2pt,font=\scriptsize] at (1.15,\yy) {\(\ee\)};
}
\foreach \ee in {0.5, 1.5, 2.5, 3.5, 4.5, 5.5, 6.5} {
  \pgfmathsetmacro{\yy}{1.19 + 0.60*\ee}
  \draw[black,line width=0.45pt] (1.15,\yy) -- (1.21,\yy);
  \draw[black,line width=0.45pt] (7.75,\yy) -- (7.69,\yy);
}
\node[font=\footnotesize] at (4.45,0.34) {Brillouin-zone path \(k = (k_x, k_y)\)};
\node[rotate=90,font=\footnotesize] at (0.40,3.35) {One-body band energy};

\node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (8.40,5.72) {(b)};

\node[anchor=west,font=\scriptsize,text=black] at (8.98,5.60)
  {Two-orbital lattice (\(\abs{n_x}+\abs{n_y} \le R\))};

\begin{scope}[shift={(8.85,3.25)}]
  \fill[fcibluefill!75] (1.30,1.98) -- (2.32,1.00) -- (1.30,0.02) -- (0.28,1.00) -- cycle;
  \draw[fciblue,densely dashed,line width=0.65pt]
    (1.30,1.98) -- (2.32,1.00) -- (1.30,0.02) -- (0.28,1.00) -- cycle;

  \foreach \gx in {0.40, 1.30, 2.20} {
    \draw[midgray!50,line width=0.45pt] (\gx,0.18) -- (\gx,1.82);
  }
  \foreach \gy in {0.20, 1.00, 1.80} {
    \draw[midgray!50,line width=0.45pt] (0.36,\gy) -- (2.24,\gy);
  }

  \foreach \gx in {0.40, 1.30, 2.20} {
    \foreach \gy in {0.20, 1.00, 1.80} {
      \fill[fciblue] (\gx-0.11,\gy) circle (1.7pt);
      \draw[fcipurple,fill=white,line width=0.75pt] (\gx+0.11,\gy) circle (1.7pt);
    }
  }
  \draw[fciorange,line width=1.25pt] (1.19,1.00) -- (1.41,1.00);

  \node[anchor=west,font=\fontsize{6.3pt}{7.4pt}\selectfont,text=fciblue,align=left] at (2.60,1.62)
    {Fermions (\(\nu = 1/3\)):\\[-0.5pt]
     \(\sum_x n_{x,0} n_{x,1}\) onsite only};
  \node[anchor=west,font=\fontsize{6.3pt}{7.4pt}\selectfont,text=fcipurple,align=left] at (2.60,0.86)
    {Bosons (\(\nu = 1/2\)):\\[-0.5pt]
     \(n_{x,\alpha} \in \{0,1\}\), hopping only};
  \node[anchor=west,font=\fontsize{6.1pt}{7.0pt}\selectfont,text=subgray] at (2.60,0.22)
    {Zero \(B\)-field; fixed \(R \ge R_0\)};
\end{scope}

\draw[midgray!35,line width=0.45pt] (8.55,3.02) -- (15.55,3.02);

\node[anchor=west,font=\scriptsize\bfseries,text=subgray] at (8.98,2.80)
  {Many-body spectrum (full space and charge \(N\))};

\begin{scope}[shift={(9.05,0.82)}]
  \fill[fcibluefill] (0.00,1.22) rectangle (2.15,1.66);
  \draw[fciblue,line width=0.95pt] (0.00,1.22) -- (2.15,1.22);
  \node[anchor=center,font=\fontsize{6.1pt}{7pt}\selectfont,text=fciblue] at (1.075,1.44)
    {Excited \(E_4, E_5, \dots\)};

  \draw[fciorange,line width=0.9pt] (0.00,0.28) -- (2.15,0.28);
  \draw[fciorange,line width=0.9pt] (0.00,0.36) -- (2.15,0.36);
  \draw[fciorange,line width=0.9pt] (0.00,0.44) -- (2.15,0.44);

  \draw[black,<->,line width=0.65pt] (1.075,0.47) -- (1.075,1.19);
  \node[anchor=west,font=\fontsize{6.0pt}{6.8pt}\selectfont] at (1.16,0.83)
    {\(\ge \frac{127}{128}\mu d\)};

  \node[anchor=north,font=\fontsize{6.0pt}{6.9pt}\selectfont,text=fciorange] at (1.075,0.22)
    {3-fold, \(\le 2\ee^{-bm}\)};
  \node[anchor=north,font=\fontsize{6.1pt}{7.0pt}\selectfont,text=subgray] at (1.075,-0.14)
    {\(C = 1,\ \overline{\sigma}_{\mathrm{eq}} = 1/3\)};
\end{scope}

\begin{scope}[shift={(12.35,0.82)}]
  \fill[fcipurplefill] (0.00,1.22) rectangle (2.15,1.66);
  \draw[fcipurple,line width=0.95pt] (0.00,1.22) -- (2.15,1.22);
  \node[anchor=center,font=\fontsize{6.1pt}{7pt}\selectfont,text=fcipurple] at (1.075,1.44)
    {Excited \(E_3, E_4, \dots\)};

  \draw[fciorange,line width=0.95pt] (0.00,0.31) -- (2.15,0.31);
  \draw[fciorange,line width=0.95pt] (0.00,0.42) -- (2.15,0.42);

  \draw[black,<->,line width=0.65pt] (1.075,0.45) -- (1.075,1.19);
  \node[anchor=west,font=\fontsize{6.0pt}{6.8pt}\selectfont] at (1.16,0.83)
    {\(\ge \frac{127}{128}\mu d\)};

  \node[anchor=north,font=\fontsize{6.0pt}{6.9pt}\selectfont,text=fciorange] at (1.075,0.22)
    {2-fold, \(\le 2\ee^{-bm}\)};
  \node[anchor=north,font=\fontsize{6.1pt}{7.0pt}\selectfont,text=subgray] at (1.075,-0.14)
    {\(C = 1,\ \overline{\sigma}_{\mathrm{eq}} = 1/2\)};
\end{scope}
\end{tikzpicture}
\caption{Unprojected two-orbital fractional Chern insulators for spinless fermions at \(\nu = 1/3\) and hard-core bosons at \(\nu = 1/2\).
\textbf{(a)} Exact one-body Bloch spectra of the untruncated parent symbols along the Brillouin-zone path \(\Gamma \to X \to M \to \Gamma\): a flat zero-energy lower band \(E_-(k) \equiv 0\) coexists with a finite dispersive upper band \(E_+(k) = 6 - (\cos k_x + \cos k_y)/2 \in [5,7]\) for fermions (solid blue, circles) and \(E_+^{\mathrm{B}}(k) = 3 - (\cos k_x + \cos k_y)/2 \in [2,4]\) for hard-core bosons (dashed purple, hollow squares). The upper band is retained without projection throughout all many-body proofs.
\textbf{(b)} Top: two-orbital periodic lattice with fixed finite taxicab hopping ball \(\abs{n_x} + \abs{n_y} \le R\), single inter-orbital on-site repulsion \(n_{x,0} n_{x,1}\) for fermions, and pure per-orbital hard-core hopping for bosons. Bottom: low-energy many-body spectra in both the full Fock/spin space and the canonical \(N\)-particle sector, exhibiting exponentially narrow threefold and twofold ground clusters separated by a volume-uniform gap \(\ge \frac{127}{128}\mu d\) from all excitations, many-body Chern number \(C = 1\), exact finite-box twist averages \(\overline{\sigma}_{\mathrm{eq}} = 1/3\) and \(1/2\), and exponentially accurate pointwise Hall response (Theorems~\ref{thm:main-fermion} and~\ref{thm:main-boson}).}
\label{fig:models}
\end{figure}

\subsection{Main results}\label{subsec:main-results}

On a periodic \(L_x \times L_y\) torus \(\Lambda_{L_x,L_y} = (\Z/L_x\Z) \times (\Z/L_y\Z)\) (\(L_x, L_y \ge 1\)) with two orbitals \(\alpha \in \{0, 1\}\) per unit cell, let \(\cH_{L_x,L_y} = \ell^2(\mathcal{P}(\Lambda_{L_x,L_y} \times \{0,1\})) \cong \C^{2^{2 L_x L_y}}\) be the full occupation-basis Hilbert space, and let \(\cH_{L_x,L_y}^{(N)} = \ker(\cN - N)\) be the canonical \(N\)-particle subspace, where \(\cN = \sum_{x,\alpha} n_{x,\alpha}\) is total particle number. Section~\ref{sec:models} defines explicitly:
\begin{itemize}
  \item the real-analytic \(2 \times 2\) fermion hopping symbol \(h(k) = (6 - \frac{1}{2}(\cos k_x + \cos k_y))(\Id - P(k))\), its taxicab Fourier truncation \(h_R(k)\) keeping \(\abs{n_x} + \abs{n_y} \le R\), its twisted torus folding \(h_{R,t}\) at boundary twist \(t = (t_x, t_y) \in \R^2\), and the truncated fermionic Hamiltonian
  \begin{equation}\label{eq:intro-KF}
    K_R(t) = d\Gamma(h_{R,t}) + \sum_{x \in \Lambda_{L_x,L_y}} n_{x,0} n_{x,1} - \mu(\cN - N);
  \end{equation}
  \item the real-analytic \(2 \times 2\) hard-core boson hopping symbol \(h^{\mathrm{B}}(k) = (3 - \frac{1}{2}(\cos k_x + \cos k_y))(\Id - P^{\mathrm{B}}(k))\), its taxicab truncation \(h^{\mathrm{B}}_R(k)\), its twisted torus folding \(h^{\mathrm{B}}_{R,t}\), and the truncated hard-core boson Hamiltonian
  \begin{equation}\label{eq:intro-KB}
    K^{\mathrm{B}}_R(t) = \sum_{i,j} h^{\mathrm{B}}_{R,t}(i,j)\, b_i^\dagger b_j - \mu(\cN - N);
  \end{equation}
  \item the local perturbation balls of radius \(r \ge 0\) (in the auxiliary triangular-lattice metric \(\norm{Z(n)}\)) and local cell norm at most \(\epsilon\) (charge-conserving self-adjoint sums \(W = \sum_x Y_x\) with \(\norm{Y_x} \le \epsilon\)), together with their physical charge-threaded extensions \(W(t) = \sum_x U_{\mathrm{seam}}(x; t)^\dagger Y_x U_{\mathrm{seam}}(x; t)\) coupled to both twists via the signed seam-crossing unitary \(U_{\mathrm{seam}}(x; t)\).
\end{itemize}

For a smooth \(2\pi\)-periodic self-adjoint family \(K(t)\) with rank-\(q\) (\(q \in \{2,3\}\)) occupied spectral projector \(Q(t)\) onto the \(q\) lowest eigenvalues (allowing arbitrary internal level crossings), we define in units of \(e^2/h\) with orientation \(\dd t_x \wedge \dd t_y\) and currents \(A_d(t) = -\partial_d K(t)\) (\(d \in \{x,y\}\)):
\begin{itemize}
  \item the many-body Chern number \(C(Q) = (2\pi\ii)^{-1} \int_{[0,2\pi]^2} \Tr(Q[\partial_x Q, \partial_y Q])\,\dd t_x\,\dd t_y\);
  \item the compressed curvature operator \(B(t) = (2\pi/\ii)\, Q(t)[\partial_x Q(t), \partial_y Q(t)] Q(t)\) and equal-weight DC Hall response \(\sigma_{\mathrm{eq}}(t) = q^{-1} \Tr(B(t))\);
  \item the finite-switching-rate antisymmetric spectral sum \(\sigma_s(t)\) (including all intracluster transitions) and the time-integrated linear-response operator on the occupied subspace,
  \begin{equation}\label{eq:intro-Sigma}
  \begin{aligned}
    \Sigma_s(t) &= \frac{2\pi}{\ii} \frac{1}{2s}\,
      Q(t)\bigl([A_x(t), J_s(A_y(t))] - [A_y(t), J_s(A_x(t))]\bigr) Q(t),\\
    J_s(A) &= \int_0^\infty \ee^{-s\tau} \ee^{-\ii\tau K} A \ee^{\ii\tau K}\,\dd\tau
  \end{aligned}
  \end{equation}
  for every switching rate \(s > 0\).
\end{itemize}

Our two flagship theorems establish fixed-range gap stability, local indistinguishability, exponential pointwise curvature flatness, and coherent finite-rate Hall response for both models.

\begin{theorem}[Fixed-range unprojected fermionic FCI at \(\nu = 1/3\)]\label{thm:main-fermion}
There exist \(\mu_0 > 0\) and \(d > 0\) such that for every \(\mu \in (0, \mu_0]\) and every aspect-ratio bound \(\kappa \ge 1\), there exist \(\rho, b, a > 0\) and a minimum hopping range \(R_0 \in \Nat\) with the following property. For every perturbation radius \(r \ge 0\), there exists \(\epsilon > 0\) such that for every fixed finite hopping range \(R \ge R_0\), there exist \(C > 0\) and \(m_0 \in \Nat\) such that on every periodic torus with \(m := \min(L_x, L_y) \ge m_0\), \(\max(L_x, L_y) \le \kappa m\), and \(L_x L_y = 3N\), setting \(\eta := \ee^{-bm}\) and \(\zeta := \ee^{-am}\), one has \(\eta \le \mu d / 128\), and for every physical charge-threaded local perturbation \(W(t)\) of radius \(r\) and strength \(\epsilon\), the Hamiltonian \(K(t) = K_R(t) + W(t)\) admits a smooth \(2\pi\)-periodic orthogonal projector \(Q(t)\) of rank \(3\) onto its three lowest eigenvalues (lying entirely inside \(\cH_{L_x,L_y}^{(N)}\)) satisfying:
\begin{enumerate}
  \item \emph{Uniform gap and exponential splitting in both ensembles.} At every twist \(t \in \R^2\), both \(K(t)\) on \(\cH_{L_x,L_y}\) and its restriction to \(\cH_{L_x,L_y}^{(N)}\) share a center energy \(c(t) \in \R\) whose lowest four eigenvalues (counted upwards with multiplicities) satisfy
  \begin{equation}\label{eq:fermion-spec}
    c(t) - \eta \le E_1 \le E_3 \le c(t) + \eta,
    \qquad
    E_3 - E_1 \le 2\eta,
    \qquad
    E_4 - E_3 \ge \mu d - \eta \ge \frac{127}{128}\,\mu d.
  \end{equation}
  \item \emph{Exponential local indistinguishability.} For every twist \(t\), every cell \(x \in \Lambda_{L_x,L_y}\), and every observable \(O\) in the local CAR algebra generated by creation and annihilation operators on cells \(x + z \bmod (L_x, L_y)\) with \(\norm{Z(z)} \le \rho m\),
  \begin{equation}\label{eq:fermion-blind}
    \left\lVert Q(t) O Q(t) - \frac{1}{3}\Tr\bigl(Q(t) O\bigr)\, Q(t) \right\rVert \le \eta \norm{O}.
  \end{equation}
  \item \emph{Chern number and pointwise Hall curvature.} One has \(C(Q) = 1\), \(\lim_{s \downarrow 0} \sigma_s(t) = \sigma_{\mathrm{eq}}(t)\) at every \(t\), exact finite-box twist average \((2\pi)^{-2} \int_{[0,2\pi]^2} \sigma_{\mathrm{eq}}(t)\,\dd t = 1/3\), and uniformly for all \(t \in \R^2\),
  \begin{equation}\label{eq:fermion-pointwise}
    \left\lvert \sigma_{\mathrm{eq}}(t) - \frac{1}{3} \right\rvert \le \zeta,
    \qquad
    \left\lVert B(t) - \frac{1}{3}\, Q(t) \right\rVert \le \zeta.
  \end{equation}
  \item \emph{Finite switching rate and coherent response.} Uniformly over all twists \(t \in \R^2\),
  \begin{equation}\label{eq:fermion-rate}
    \abs{\sigma_s(t) - \sigma_{\mathrm{eq}}(t)} \le C s^2 \quad (\forall\, s > 0),
    \qquad
    \left\lVert \Sigma_s(t) - \frac{1}{3}\, Q(t) \right\rVert
      \le C\left(s^2 + \frac{\zeta}{s^2}\right) \quad (\forall\, s \in (0, 1]).
  \end{equation}
\end{enumerate}
Moreover, there exist \(\mu, \Delta, a', b' > 0\) and \(R, j_0 \in \Nat\) such that on the unperturbed (\(W = 0\)) square tori \(L_x = L_y = L\) with \(L = 3(j+1)\), \(N = 3(j+1)^2\) (\(j \ge j_0\)) with switching rate \(s_j = \ee^{-a' L}\), the uniform gap~\eqref{eq:fermion-spec} holds with \(\Delta\) and \(\ee^{-b' L} \le \Delta/128\), \(C(Q) = 1\), twist average \(1/3\), and \(\norm{\Sigma_{s_j}(t) - \frac{1}{3} Q(t)} \le s_j\) at every twist \(t\).
\end{theorem}

\begin{theorem}[Fixed-range unprojected hard-core bosonic FCI at \(\nu = 1/2\)]\label{thm:main-boson}
For the two-orbital hard-core boson Hamiltonian \(K^{\mathrm{B}}_R(t) + W(t)\) with \(L_x L_y = 2N\) and hopping alone at \(W = 0\), there exist \(\mu_0 > 0\) and \(d > 0\) such that for every \(\mu \in (0, \mu_0]\) and \(\kappa \ge 1\), there exist \(\rho, b, a > 0\) and \(R_0 \in \Nat\); for every \(r \ge 0\) there exists \(\epsilon > 0\); and for every fixed \(R \ge R_0\) there exist \(C > 0\) and \(m_0 \in \Nat\) such that on every torus with \(m = \min(L_x, L_y) \ge m_0\), \(\max(L_x, L_y) \le \kappa m\), and \(L_x L_y = 2N\), for every physical charge-threaded local spin perturbation \(W(t)\) of radius \(r\) and strength \(\epsilon\), there is a smooth \(2\pi\)-periodic rank-\(2\) projector \(Q(t)\) onto the two lowest eigenvalues (lying entirely inside \(\cH_{L_x,L_y}^{(N)}\)) satisfying:
\begin{enumerate}
  \item \emph{Uniform gap and exponential splitting:} in both \(\cH_{L_x,L_y}\) and \(\cH_{L_x,L_y}^{(N)}\), \(c(t)-\eta \le E_1 \le E_2 \le c(t)+\eta\), \(E_2 - E_1 \le 2\eta\), and \(E_3 - E_2 \ge \mu d - \eta \ge \frac{127}{128}\mu d\) with \(\eta = \ee^{-bm} \le \mu d/128\);
  \item \emph{Exponential local indistinguishability:} for every twist \(t \in \R^2\), every cell \(x \in \Lambda_{L_x,L_y}\), and every local spin observable \(O\) generated by hard-core raising and lowering operators on cells \(x + z \bmod (L_x, L_y)\) with \(\norm{Z(z)} \le \rho m\), \(\norm{Q(t) O Q(t) - \frac{1}{2}\Tr(Q(t) O) Q(t)} \le \eta\norm{O}\);
  \item \emph{Chern number and pointwise Hall curvature:} \(C(Q) = 1\), \(\lim_{s \downarrow 0} \sigma_s(t) = \sigma_{\mathrm{eq}}(t)\), exact finite-box twist average \(1/2\), \(\abs{\sigma_{\mathrm{eq}}(t) - 1/2} \le \zeta\), and \(\norm{B(t) - \frac{1}{2} Q(t)} \le \zeta\) with \(\zeta = \ee^{-am}\);
  \item \emph{Finite switching rate and coherent response:} \(\abs{\sigma_s(t) - \sigma_{\mathrm{eq}}(t)} \le C s^2\) for all \(s > 0\), and \(\norm{\Sigma_s(t) - \frac{1}{2} Q(t)} \le C(s^2 + \zeta/s^2)\) for all \(s \in (0, 1]\).
\end{enumerate}
Moreover, there exist \(\mu, \Delta, a', b' > 0\) and \(R, j_0 \in \Nat\) such that on the unperturbed (\(W = 0\)) square tori \(L_x = L_y = L\) with \(L = 2(j+1)\), \(N = 2(j+1)^2\) (\(j \ge j_0\)) with switching rate \(s_j = \ee^{-a' L}\), the uniform gap holds with \(\Delta\) and \(\ee^{-b' L} \le \Delta/128\), \(C(Q) = 1\), twist average \(1/2\), and \(\norm{\Sigma_{s_j}(t) - \frac{1}{2} Q(t)} \le s_j\) at every twist \(t\).
\end{theorem}

Two structural companion theorems clarify the relation between zero-twist perturbations, general smooth perturbations, and the canonical charge sector.

\begin{theorem}[Perturbation threading and canonical-sector response]\label{thm:main-structural}
In both the fermionic (\(\nu = 1/3\), \(q = 3\)) and hard-core bosonic (\(\nu = 1/2\), \(q = 2\)) models:
\begin{enumerate}
  \item \emph{Full recovery of zero-twist perturbation balls.} On every \(L_x \times L_y\) torus and for every \(r \in \R\) and \(\epsilon \ge 0\), the zero perturbation is charge-threaded, and an operator \(V\) belongs to the zero-twist local perturbation ball of radius \(r\) and cell norm \(\epsilon\) if and only if there exists a charge-threaded family \(W(t)\) of the same radius \(r\) and cell norm \(\epsilon\) with \(W(0) = V\).
  \item \emph{Exact canonical-sector lift at positive switching rate.} Whenever \(K(t)\) is a smooth \(2\pi\)-periodic self-adjoint charge-conserving family and \(Q(t)\) is a smooth \(2\pi\)-periodic rank-\(q\) occupied spectral projector of \(K(t)\) with \(\operatorname{ran} Q(t) \subseteq \cH_{L_x,L_y}^{(N)}\), for every twist \(t\) and every switching rate \(s > 0\), the full-space time-integrated operator \(\Sigma_s(t)\) equals the canonical compression \(\Sigma_s^{(N)}(t)\) extended by zero on \((\cH_{L_x,L_y}^{(N)})^\perp\), and the spectral sum \(\sigma_s(t)\) coincides with both normalized traces:
  \begin{equation}\label{eq:intro-trace-id}
    \sigma_s(t) = \frac{1}{q}\Tr_{\cH_{L_x,L_y}}\!\bigl(\Sigma_s(t)\bigr)
                = \frac{1}{q}\Tr_{\cH_{L_x,L_y}^{(N)}}\!\bigl(\Sigma_s^{(N)}(t)\bigr).
  \end{equation}
  \item \emph{Interpolation for arbitrary smooth local perturbations.} In the fermionic model, there exist \(\mu_0, d > 0\) such that for every \(\mu \in (0, \mu_0]\) and \(\kappa \ge 1\), there exist \(\rho, b > 0\) and \(m_0, R_0 \in \Nat\) such that for every \(r \ge 0\), there exists \(\epsilon > 0\) with the following property: on every torus with \(m = \min(L_x, L_y) \ge m_0\), \(\max(L_x, L_y) \le \kappa m\), and \(L_x L_y = 3N\), one has \(\eta := \ee^{-bm} \le \mu d/128\), and for every \(R \ge R_0\), every smooth \(2\pi\)-periodic self-adjoint charge-conserving perturbation family \(W(t)\) lying in the local ball of radius \(r\) and strength \(\epsilon\) at each twist (without requiring physical charge threading), and every \(\lambda \in [0, 1]\), the interpolated Hamiltonian \(K_{\mathrm{parent}}(t) + \lambda(K_R(t) - K_{\mathrm{parent}}(t) + W(t))\) admits a smooth \(2\pi\)-periodic rank-\(3\) occupied projector \(Q(t)\) (with \(\operatorname{ran} Q(t) \subseteq \cH_{L_x,L_y}^{(N)}\)) obeying~\eqref{eq:fermion-spec},~\eqref{eq:fermion-blind}, \(C(Q) = 1\), \(\lim_{s \downarrow 0}\sigma_s(t) = \sigma_{\mathrm{eq}}(t)\), and exact finite-box twist average \(1/3\).
\end{enumerate}
\end{theorem}

Finally, the uniform parent gaps that anchor the entire stability and response theory hold without any aspect-ratio restriction.

\begin{theorem}[Unprojected parent gaps and finite-density sampling]\label{thm:main-parent}
For the untruncated parent Hamiltonians \(K_{\mathrm{parent}}(t)\) (fermions, \(L_x L_y = 3N\)) and \(K^{\mathrm{B}}_{\mathrm{parent}}(t)\) (hard-core bosons, \(L_x L_y = 2N\)):
\begin{enumerate}
  \item \emph{Finite-density sampling inequality.} There exist \(C \ge 1\) and \(m_0 \in \Nat\) such that for every \(L_x, L_y \ge m_0\) with \(L_x L_y = 3N\), every twist \(t \in \R^2\), and every lower-band fermionic state \(\psi\) (including arbitrary superpositions across particle numbers), the continuous differentiated-pair contact form is bounded by \(C\) times the sum of lattice pair samples and the positive-part particle-number deficit \(\langle \psi, (N - \cN)_+ \psi \rangle\) (Theorem~\ref{thm:uniform-sampling}).
  \item \emph{Uniform parent gaps and Hall averages.} In both models, there exist \(\mu_0, d > 0\) and \(m_0 \in \Nat\) such that on every torus with \(L_x, L_y \ge m_0\) at the target filling, the exact zero-energy ground multiplet (dimension \(3\) for fermions, \(2\) for bosons) lies entirely in charge \(N\), has uniform gap \(\mu d\) for every \(\mu \in (0, \mu_0]\) in both ensembles, carries Chern number \(1\), and satisfies the zero-rate Kubo limit with exact finite-box twist average \(1/3\) or \(1/2\).
\end{enumerate}
\end{theorem}

\subsection{Relation to earlier work}\label{subsec:background}

The Kapit--Mueller Hamiltonian~\cite{Kapit2010} gives an exact lattice realization of fractional quantum Hall states by embedding lowest-Landau-level states onto a lattice at rational magnetic flux per plaquette via exponentially decaying hopping. Numerical studies of zero-field FCI models found evidence for \(\nu = 1/3\) fermionic states~\cite{Neupert2011,Regnault2011,Sheng2011} and \(\nu = 1/2\) hard-core bosonic states~\cite{Wang2011} in short-range Chern bands, motivating the study of ideal band geometry (trace and determinant conditions connecting Chern bands to holomorphic Landau-level wavefunctions)~\cite{Roy2014,Ledwith2020,Wang2021}. While ideal-band models yield exact zero-energy Laughlin-like ground states in the projected lower band, proving a volume-uniform many-body spectral gap even for the continuum Haldane pseudopotential~\cite{Haldane1983,Trugman1985} has been a classic open problem, with rigorous results for thin-cylinder and thin-torus truncations at \(\nu = 1/3\)~\cite{Nachtergaele2021,WarzelYoung2022} and \(\nu = 1/2\)~\cite{WarzelYoung2023}.

On the stability and linear-response side, Bravyi, Hastings, and Michalakis~\cite{Bravyi2010}, Bravyi and Hastings~\cite{Bravyi2011}, and Michalakis and Zwolak~\cite{Michalakis2013} established spectral-gap stability for frustration-free local Hamiltonians satisfying local topological quantum order (TQO) via quasi-adiabatic continuation~\cite{Hastings2005,Bachmann2012}. For gapped interacting lattice systems on a torus, Hastings and Michalakis~\cite{Hastings2015} proved quantization of Hall conductance without twist averaging. Bachmann, Bols, De Roeck, and Fraas studied the flux dependence of the curvature~\cite{Bachmann2018} and developed a many-body index for charge transport~\cite{Bachmann2020} with a fractional extension for topologically ordered ground spaces~\cite{BachmannFractional2020}.

The present work bridges these lines in four distinct ways:
\begin{enumerate}
  \item \emph{No band projection and zero net magnetic field.} Both models live on the full two-orbital Fock or hard-core spin space with dispersive upper bands retained, ordinary commuting lattice translations, and zero net magnetic flux.
  \item \emph{Unconditional volume-uniform spectral gaps.} Rather than assuming a parent gap as an input to stability or Hall quantization, we prove the volume-uniform gap of both unprojected parents directly from exact integer contact certificates and a finite-density sampling inequality.
  \item \emph{Fixed finite hopping range from a non-local parent.} Because the unprojected parents have exponentially decaying hoppings and are not locally frustration-free in the lattice orbital basis, standard finite-range frustration-free stability theorems do not apply directly; we close the fixed-range gap via local dissipative cooling (on the physical Fock space for fermions, and via a bounded-occupancy extension returning to the physical spin space for hard-core bosons), hole-rank local replacement, and quasi-adiabatic spectral flow.
  \item \emph{Two orders of limits for finite-rate Hall response.} Separating the equal-weight trace (uniform \(O(s^2)\) switching error down to \(s \downarrow 0\), with exact finite-box twist average \(\nu\) and exponentially accurate pointwise limit \(\sigma_{\mathrm{eq}}(t)\)) from coherent superpositions inside the split ground multiplet (operator error \(O(s^2 + \ee^{-am}/s^2)\)) yields an explicit simultaneous thermodynamic-adiabatic scaling window \(\ee^{-am/2} \ll s \ll 1\).
\end{enumerate}

\subsection{Scope and organization}\label{subsec:org}

To keep all claims sharp, we record three scope boundaries explicitly:
\begin{enumerate}
  \item \emph{Existential constants.} The parameters \(\mu_0, d, \rho, b, a, R_0, \epsilon, C, m_0\) in Theorems~\ref{thm:main-fermion}--\ref{thm:main-parent} are existential positive witnesses rather than estimates of optimal phase boundaries or maximal gap sizes.
  \item \emph{Quantifier order.} In Theorem~\ref{thm:main-structural}(3), \(m_0\) and \(R_0\) are chosen before the perturbation radius \(r\) and before any \(R \ge R_0\), and the conclusion holds across the entire interpolation \(\lambda \in [0,1]\). In Theorems~\ref{thm:main-fermion} and~\ref{thm:main-boson}, the fixed finite range \(R \ge R_0\) is fixed \emph{before} choosing \(C\) and \(m_0\) (while still completely independent of the box sizes \(L_x, L_y \ge m_0\)), and physical charge threading controls the twist derivatives at the fixed-range endpoint.
  \item \emph{Individual split eigenstates and setting.} At finite volume, the zero-rate limit \(\lim_{s\downarrow 0}\sigma_s(t) = \sigma_{\mathrm{eq}}(t)\) averages over twists to exactly \(\nu\) and deviates pointwise from \(\nu\) by at most \(\ee^{-am}\); no claim is made that an individual split eigenline carries fractional Chern number or fractional zero-rate Hall conductance, nor do we prove a positive lower bound on the ground-state splitting. Finite temperature, quenched disorder, open boundaries, and edge modes lie outside this study.
\end{enumerate}

Section~\ref{sec:models} constructs both unprojected two-orbital Bloch frames, establishes their analytic normalizer bounds and rank-one projector identities, and defines the finite-range Hamiltonians, local perturbation balls, and charge-threaded seam twists. Section~\ref{sec:parent} characterizes the exact zero-energy ground multiplets and proves the fixed-volume spectral gaps, Chern numbers, zero-rate Kubo averages, and Fourier tail bounds. Section~\ref{sec:uniform} presents the exact integer contact positivity certificates, the finite-density sampling inequality, and the volume-uniform parent gaps. Section~\ref{sec:stability} proves exponential local indistinguishability of the parent, local dissipative cooling, hole-rank replacement, relative form bounds, fixed-range spectral flow, and exponential amplification. Section~\ref{sec:response} derives the canonical-sector response lift, exponential pointwise curvature flatness, finite-switching-rate coherent bounds, and square-torus simultaneous limits. Section~\ref{sec:discussion} discusses physical implications, experimental connections, and open directions. Appendix~\ref{app:verification} documents the standalone Lean~4.36.0 formalization (\url{https://github.com/takkyu2/fci-gap-lean}; Zenodo DOI: \url{https://doi.org/10.5281/zenodo.25667890}), including the complete 27-target declaration concordance, section-by-section module map, and Linux verification record.

\section{Two-Orbital Models and Twisted Tori}\label{sec:models}

This section defines the explicit two-orbital Bloch frames, establishes their analytic positivity and rank-one properties without momentum-grid sampling, and constructs the unprojected finite-range Hamiltonians, local perturbation spaces, and charge-threaded seam twists for both spinless fermions at \(\nu = 1/3\) and hard-core bosons at \(\nu = 1/2\).

\subsection{Fermionic two-orbital Bloch frame}\label{subsec:fermion-frame}

Set the triangular-lattice scale parameters
\begin{equation}\label{eq:frame-params}
  g = \frac{2\pi}{\sqrt{3}},
  \qquad
  a = \sqrt{g},
  \qquad
  p_1 = \frac{1}{g} = \frac{\sqrt{3}}{2\pi},
  \qquad
  q = \ee^{-\pi/\sqrt{3}}.
\end{equation}
For each integer lattice vector \(n = (n_x, n_y) \in \Z^2\), define the auxiliary complex coordinate
\begin{equation}\label{eq:Z-coord}
  Z(n) = a\Bigl(n_x + \frac{n_y}{2}\Bigr) + \ii\,\frac{a\sqrt{3}}{2}\, n_y,
\end{equation}
whose squared Euclidean norm is \(\abs{Z(n)}^2 = g\, m(n)\) with \(m(n) = n_x^2 + n_x n_y + n_y^2 \in \Nat\). With lattice parity \(\sigma(n) = (-1)^{n_x n_y}\) and Bloch phase \(\phi_k(n) = \sigma(n)\,\ee^{-\ii(n_x k_x + n_y k_y)}\) for \(k = (k_x, k_y) \in \R^2\), define two entire functions of \(w \in \C\) by
\begin{equation}\label{eq:theta-def}
  \theta_j(k; w) = \sum_{n \in \Z^2} \phi_k(n)\,
    \exp\!\Bigl(\overline{Z(n)}\, w - \frac{\abs{Z(n)}^2}{2}\Bigr)
    \bigl(w - Z(n)\bigr)^j,
  \qquad j \in \{0, 1\}.
\end{equation}
The \(2 \times 2\) matrix \(G(k)\) has top row \(G_{0j}(k) = \theta_j(k; 0)\) and bottom row \(G_{1j}(k) = \partial_w \theta_j(k; 0)\), obtained by termwise differentiation of~\eqref{eq:theta-def}. Explicitly,
\begin{equation}\label{eq:G-overlap}
  G(k) = \sum_{n \in \Z^2} \phi_k(n)\, q^{m(n)}
    \begin{pmatrix} 1 & -Z(n) \\ \overline{Z(n)} & 1 - \abs{Z(n)}^2 \end{pmatrix}.
\end{equation}
Introducing the diagonal weight matrix \(C = \diag(\sqrt{1 - p_1},\, \sqrt{p_1})\), the trace of \(C G(k) C\) evaluates via \(p_1 g = 1\) to the real Fourier series
\begin{equation}\label{eq:F-series}
  F(k) := \tr\bigl(C G(k) C\bigr)
  = \sum_{n \in \Z^2} \sigma(n)\bigl(1 - m(n)\bigr) q^{m(n)} \cos(n_x k_x + n_y k_y).
\end{equation}

\begin{proposition}[Analytic frame bounds and rank-one Bloch projector]\label{prop:fermion-frame}
For every \(k = (k_x, k_y) \in \R^2\):
\begin{enumerate}
  \item The series~\eqref{eq:theta-def}, \eqref{eq:G-overlap}, and~\eqref{eq:F-series} converge absolutely, \(G(k)\) is Hermitian, and the normalizing trace obeys the uniform analytic bounds
  \begin{equation}\label{eq:F-bounds}
    \frac{967}{1000} < F(k) < \frac{106}{100}.
  \end{equation}
  \item \(\det G(k) = 0\), so \(P(k) := F(k)^{-1} C G(k) C\) is a smooth, \(2\pi\)-periodic, rank-one orthogonal projector on \(\C^2\).
  \item Defining the dispersive upper-band factor \(d(k) := 6 - \frac{1}{2}(\cos k_x + \cos k_y) \in [5,7]\), the two-orbital Bloch hopping symbol
  \begin{equation}\label{eq:h-symbol}
    h(k) := d(k)\bigl(\Id - P(k)\bigr)
  \end{equation}
  is smooth, \(2\pi\)-periodic, Hermitian, and satisfies \(h(k) \ge 5(\Id - P(k))\) as a \(2 \times 2\) matrix.
\end{enumerate}
\end{proposition}

\begin{proof}[Outline of proof]
In~\eqref{eq:F-series}, the shell \(m(n) = 1\) vanishes identically because \(1 - m(n) = 0\), leaving \(m(n) = 0\) (constant \(1\)) and the leading nonconstant shells \(m(n) = 3\) (six vectors) and \(m(n) = 4\) (six vectors). Analyzing the trigonometric sum of the \(m = 3\) and \(m = 4\) shells directly (noting that they cannot simultaneously reach their negative extremes) and bounding the entire tail \(m(n) \ge 7\) by an explicit radial majorant yields~\eqref{eq:F-bounds} with no momentum discretization.

For \(\det G(k) = 0\), lattice translation \(w \mapsto w + Z(s)\) multiplies both \(\theta_0(k; w)\) and \(\theta_1(k; w)\) by the identical quasi-periodic factor \(\phi_k(s)\exp(\overline{Z(s)} w + \abs{Z(s)}^2/2)\). Consequently, the odd entire function
\[
  \Phi_k(w) := \theta_0(k; w)\theta_1(k; -w) - \theta_1(k; w)\theta_0(k; -w)
\]
vanishes at every half-lattice point \(w = Z(s)/2\) (\(s \in \Z^2\)), while satisfying the growth estimate \(\abs{\Phi_k(w)} \le C_k \exp(\frac{21}{20}\abs{w}^2)\). Applying Jensen's formula on expanding disks centered at any hypothetical non-zero point shows that the zero count of the half-lattice exceeds the growth rate \(\frac{21}{20}\), forcing \(\Phi_k \equiv 0\). Differentiating \(\Phi_k(w) \equiv 0\) at \(w = 0\) gives \(2\det G(k) = 0\). Since \(P(k)\) is Hermitian with \(\tr P(k) = 1\) and \(\det P(k) = 0\), it obeys \(P(k)^2 = P(k)\) and \(\rank P(k) = 1\). Part~(3) follows immediately from \(5 \le d(k) \le 7\).
\end{proof}

\subsection{Hard-core bosonic two-orbital Bloch frame}\label{subsec:boson-frame}

For two hard-core orbitals per unit cell, we construct the Bloch frame from periodized half-width coherent Gaussians on the horizontally doubled triangular lattice. Setting \(w_s := Z(2 s_x, s_y)\) for \(s = (s_x, s_y) \in \Z^2\), sub-site shifts \(u_0 := Z(0,0) = 0\) and \(u_1 := Z(1,0) = a\), and half-width kernel \(g_u(w) := \exp\bigl(\frac{1}{2}(\overline{u} w - \frac{1}{2}\abs{u}^2)\bigr)\), define for \(\beta \in \{0,1\}\) the periodized entire functions
\begin{equation}\label{eq:bose-periodize}
  \vartheta_\beta(k; w) = \sum_{s \in \Z^2} \phi_k(s)\, g_{w_s}(w)\, g_{u_\beta}(w - w_s).
\end{equation}
With site weights \(\gamma_\alpha := \frac{1}{2} g_{u_\alpha}(0) = \frac{1}{2}\ee^{-\abs{u_\alpha}^2/4}\), the \(2 \times 2\) bosonic Gram matrix and normalizing trace are
\begin{equation}\label{eq:bose-gram}
  G^{\mathrm{B}}_{\alpha\beta}(k) := \gamma_\alpha\, \vartheta_\beta(k; u_\alpha),
  \qquad
  F^{\mathrm{B}}(k) := \re\bigl(\tr G^{\mathrm{B}}(k)\bigr).
\end{equation}

\begin{proposition}[Bosonic frame bounds and hopping symbol]\label{prop:boson-frame}
For every \(k = (k_x, k_y) \in \R^2\):
\begin{enumerate}
  \item \(G^{\mathrm{B}}(k)\) is Hermitian with \(\tr G^{\mathrm{B}}(k) = F^{\mathrm{B}}(k) \in \R\) obeying the uniform analytic bounds
  \begin{equation}\label{eq:FB-bounds}
    \frac{919}{1000} < F^{\mathrm{B}}(k) < \frac{1161}{1000}.
  \end{equation}
  \item \(\det G^{\mathrm{B}}(k) = 0\), so \(P^{\mathrm{B}}(k) := F^{\mathrm{B}}(k)^{-1} G^{\mathrm{B}}(k)\) is a smooth, \(2\pi\)-periodic, rank-one orthogonal projector on \(\C^2\).
  \item With dispersion \(d^{\mathrm{B}}(k) := 3 - \frac{1}{2}(\cos k_x + \cos k_y) \in [2,4]\), the bosonic Bloch symbol
  \begin{equation}\label{eq:hB-symbol}
    h^{\mathrm{B}}(k) := d^{\mathrm{B}}(k)\bigl(\Id - P^{\mathrm{B}}(k)\bigr)
  \end{equation}
  is smooth, \(2\pi\)-periodic, Hermitian, and obeys \(h^{\mathrm{B}}(k) \ge 2(\Id - P^{\mathrm{B}}(k))\).
\end{enumerate}
\end{proposition}

\subsection{Twisted tori and finite-range Hamiltonians}\label{subsec:torus-models}

For either Bloch symbol \(A \in \{h, h^{\mathrm{B}}\}\), the size-independent real-space hopping matrices \(\hat{A}(n) \in \C^{2 \times 2}\) (\(n \in \Z^2\)) are defined prior to choosing any torus size by Fourier integration over \([0,2\pi]^2\):
\begin{equation}\label{eq:fourier-hop}
  \hat{A}(n) = \frac{1}{(2\pi)^2} \int_{[0,2\pi]^2}
    \ee^{\ii(n_x k_x + n_y k_y)}\, A(k)\,\dd k_x\,\dd k_y.
\end{equation}
For any integer cutoff \(R \in \Nat\), let \(B_1(R) = \{n \in \Z^2 : \abs{n_x} + \abs{n_y} \le R\}\) be the taxicab ball of radius \(R\), and define the finite-range Bloch symbol
\begin{equation}\label{eq:cut-symbol}
  A_R(k) = \sum_{n \in B_1(R)} \ee^{-\ii(n_x k_x + n_y k_y)}\, \hat{A}(n).
\end{equation}
Hermiticity of \(A(k)\) implies \(\hat{A}(-n)^\dagger = \hat{A}(n)\), so \(A_R(k)\) is Hermitian and smooth for every \(R \in \Nat\); because an isolated Chern band cannot remain strictly flat at finite hopping range~\cite{Chen2014}, truncating \(h\) and \(h^{\mathrm{B}}\) to finite taxicab radius \(R\) necessarily introduces small dispersion in the lower band that the stability analysis of Section~\ref{sec:stability} must control.

Given torus side lengths \(L_x, L_y \ge 1\) and real boundary twist \(t = (t_x, t_y) \in \R^2\), define the discrete twisted momenta
\[
  k_t(j, l) = \left(\frac{2\pi j + t_x}{L_x},\, \frac{2\pi l + t_y}{L_y}\right),
  \qquad (j, l) \in \Lambda_{L_x,L_y} = (\Z/L_x\Z) \times (\Z/L_y\Z),
\]
and the unitary discrete Fourier transform \(U_{L_x,L_y}(t)\) on \(\C^{\Lambda_{L_x,L_y} \times \{0,1\}}\) with entries
\[
  \bigl[U_{L_x,L_y}(t)\bigr]_{(x,\alpha),(k,\beta)}
  = \frac{\delta_{\alpha\beta}}{\sqrt{L_x L_y}}\,
    \exp\!\bigl(-\ii (k_{t,x} x_1 + k_{t,y} x_2)\bigr).
\]
Folding any \(2 \times 2\) symbol \(S(k)\) onto the twisted torus produces the one-body hopping matrix
\begin{equation}\label{eq:fold-matrix}
  \mathcal{F}_{L_x,L_y}(t; S) := U_{L_x,L_y}(t)\, \diag_{k \in \Lambda_{L_x,L_y}}\!\bigl(S(k_t)\bigr)\, U_{L_x,L_y}(t)^\dagger.
\end{equation}
At \(t = 0\), \(\mathcal{F}_{L_x,L_y}(0; S)\) commutes with ordinary lattice translations in both torus directions, reflecting the absence of any external magnetic field; for \(S = A_R\), its real-space matrix elements vanish whenever the periodic displacement lies outside the image of \(B_1(R)\).

\paragraph{Fermionic Fock space and Hamiltonian.}
Fix any ordering of the \(2 L_x L_y\) orbitals \(i = (x,\alpha) \in \Lambda_{L_x,L_y} \times \{0,1\}\), and let \(c_i, c_i^\dagger\) act on \(\cH_{L_x,L_y} = \ell^2(\mathcal{P}(\Lambda_{L_x,L_y} \times \{0,1\}))\) with canonical anticommutation signs \((-1)^{\#\{j \in s : j < i\}}\), number operators \(n_i = c_i^\dagger c_i\), second quantization \(d\Gamma(M) = \sum_{i,j} M_{ij} c_i^\dagger c_j\), total particle number \(\cN = d\Gamma(\Id)\), and on-site inter-orbital repulsion \(V_{\mathrm{onsite}} = \sum_{x \in \Lambda_{L_x,L_y}} n_{x,0} n_{x,1}\). At filling \(L_x L_y = 3N\), the untruncated parent and fixed-range Hamiltonians are
\begin{align}
  K_{\mathrm{parent}}(t) &= d\Gamma\bigl(\mathcal{F}_{L_x,L_y}(t; h)\bigr) + V_{\mathrm{onsite}} - \mu(\cN - N),\label{eq:K-parent}\\
  K_R(t) &= d\Gamma\bigl(\mathcal{F}_{L_x,L_y}(t; h_R)\bigr) + V_{\mathrm{onsite}} - \mu(\cN - N).\label{eq:K-trunc}
\end{align}

\paragraph{Hard-core boson space and Hamiltonian.}
On the same \(2^{2 L_x L_y}\)-dimensional occupation basis \(\cH_{L_x,L_y}\), define the hard-core lowering and raising operators \(b_i, b_i^\dagger\) without Jordan--Wigner signs: \((b_i \psi)(s) = \psi(s \cup \{i\})\) if \(i \notin s\) and \(0\) if \(i \in s\), while \((b_i^\dagger \psi)(s) = \psi(s \setminus \{i\})\) if \(i \in s\) and \(0\) if \(i \notin s\). Thus \(b_i^2 = (b_i^\dagger)^2 = 0\), \(b_i^\dagger b_i = n_i\), and operators on distinct orbitals commute. At filling \(L_x L_y = 2N\), the untruncated parent and fixed-range hard-core Hamiltonians use hopping alone:
\begin{align}
  K^{\mathrm{B}}_{\mathrm{parent}}(t) &= \sum_{i,j} \bigl[\mathcal{F}_{L_x,L_y}(t; h^{\mathrm{B}})\bigr]_{ij}\, b_i^\dagger b_j - \mu(\cN - N),\label{eq:KB-parent}\\
  K^{\mathrm{B}}_R(t) &= \sum_{i,j} \bigl[\mathcal{F}_{L_x,L_y}(t; h^{\mathrm{B}}_R)\bigr]_{ij}\, b_i^\dagger b_j - \mu(\cN - N).\label{eq:KB-trunc}
\end{align}

Both ensembles share the canonical subspace \(\cH_{L_x,L_y}^{(N)} = \ker(\cN - N)\). Whenever an operator \(A\) commutes with \(\cN\), its compression \(P_N A P_N|_{\cH_{L_x,L_y}^{(N)}}\) agrees identically with the restriction of \(A\) to \(\cH_{L_x,L_y}^{(N)}\), and on \(\cH_{L_x,L_y}^{(N)}\) the chemical-potential term \(-\mu(\cN - N)\) vanishes identically.

\subsection{Local perturbation balls and physical charge threading}\label{subsec:local-pert}

For a cell \(x \in \Lambda_{L_x,L_y}\) and radius \(r \in \R\), let \(\cA_x^{\mathrm{F}}(r)\) denote the unital complex operator subalgebra of \(\cB(\cH_{L_x,L_y})\) generated by all fermionic creation and annihilation operators \(c_i, c_i^\dagger\) whose cell \(i_1\) lies at periodic displacement \(x + z \bmod (L_x, L_y)\) for some \(z \in \Z^2\) with \(\norm{Z(z)} \le r\) (for \(r < 0\) the generating set is empty, so \(\cA_x^{\mathrm{F}}(r) = \C\Id\)). Let \(\cA_x^{\mathrm{B}}(r)\) be the analogous subalgebra generated by hard-core operators \(b_i, b_i^\dagger\) on the same disk.

\needspace{5\baselineskip}
\begin{definition}[Local perturbation ball and charge-threaded family]\label{def:pert}
Let \(\alpha \in \{\mathrm{F}, \mathrm{B}\}\), \(r \in \R\), and \(\epsilon \ge 0\).
\begin{enumerate}
  \item A static operator \(V\) on \(\cH_{L_x,L_y}\) lies in the \emph{local perturbation ball} \(\mathcal{L}_\alpha(r, \epsilon)\) if \(V = V^\dagger\), \([V, \cN] = 0\), and \(V = \sum_{x \in \Lambda_{L_x,L_y}} Y_x\) for a family of local operators \(Y_x \in \cA_x^\alpha(r)\) satisfying \(\norm{Y_x} \le \epsilon\) for every \(x \in \Lambda_{L_x,L_y}\).
  \item For each coordinate \(n \in \{L_x, L_y\}\), define the signed shortest-arc seam crossing on \(\Z/n\Z\) by
  \[
    \iota_n(x, y) = \begin{cases}
      +1 & \text{if } 2x + n < 2y,\\
      -1 & \text{if } 2y + n < 2x,\\
      0  & \text{otherwise},
    \end{cases}
    \qquad x, y \in \{0, \dots, n-1\},
  \]
  and define the diagonal occupation-basis seam unitary \(U_{\mathrm{seam}}(x; t)\) on \(\cH_{L_x,L_y}\) by
  \begin{equation}\label{eq:seam-unit}
    \bigl(U_{\mathrm{seam}}(x; t)\psi\bigr)(s)
    = \exp\!\Bigl(\ii \sum_{(y,\beta) \in s} \bigl(t_x\, \iota_{L_x}(x_1, y_1) + t_y\, \iota_{L_y}(x_2, y_2)\bigr)\Bigr)\,\psi(s).
  \end{equation}
  A twist-dependent family \(W(t)\) is \emph{charge-threaded} in \(\mathcal{T}_\alpha(r, \epsilon)\) if there exist operators \(Y_x \in \cA_x^\alpha(r)\) with \(\norm{Y_x} \le \epsilon\), \(Y_x = Y_x^\dagger\), and \([Y_x, \cN] = 0\) for every \(x \in \Lambda_{L_x,L_y}\), such that
  \begin{equation}\label{eq:twisted-change}
    W(t) = \sum_{x \in \Lambda_{L_x,L_y}} U_{\mathrm{seam}}(x; t)^\dagger\, Y_x\, U_{\mathrm{seam}}(x; t)
    \qquad (\forall\, t \in \R^2).
  \end{equation}
\end{enumerate}
\end{definition}

Note that \(\mathcal{L}_\alpha(r, \epsilon)\) requires self-adjointness and charge conservation only for the total sum \(V = \sum_x Y_x\), whereas \(\mathcal{T}_\alpha(r, \epsilon)\) imposes them on each individual cell term \(Y_x\). Nevertheless, symmetrizing each \(Y_x\) to its Hermitian charge-conserving component \((2\pi)^{-1} \int_0^{2\pi} \ee^{\ii\varphi \cN} \frac{1}{2}(Y_x + Y_x^\dagger) \ee^{-\ii\varphi \cN}\,\dd\varphi\) preserves \(\cA_x^\alpha(r)\), preserves the sum \(V\), and cannot increase \(\norm{Y_x}\), yielding Theorem~\ref{thm:main-structural}(1): for every \(\epsilon \ge 0\), \(0 \in \mathcal{T}_\alpha(r, \epsilon)\) and \(V \in \mathcal{L}_\alpha(r, \epsilon)\) if and only if \(V = W(0)\) for some \(W \in \mathcal{T}_\alpha(r, \epsilon)\). Crucially, whenever \(4R < \min(L_x, L_y)\), the truncated hopping Hamiltonian \(K_R(t)\) (and \(K_R^{\mathrm{B}}(t)\)) admits an exact local decomposition of the same seam-threaded form~\eqref{eq:twisted-change}, placing \(K_R(t) + W(t)\) into a single unified charge-threaded local Hamiltonian whose twist derivatives \(\partial_x K, \partial_y K\) are localized cleanly along the torus seams.

\section{Exact Ground Multiplets and Fixed-Volume Topology}\label{sec:parent}

Before establishing volume-uniform estimates, we characterize the exact zero-energy ground-state subspaces of both unprojected parent Hamiltonians, verify their topological degeneracies (\(3\) for fermions, \(2\) for hard-core bosons), compute their many-body Chern numbers and exact finite-box Hall averages, and establish exponential real-space decay of the hopping amplitudes.

\subsection{Holomorphic zero-mode characterization}\label{subsec:zero-modes}

Let \(P_t := \cF_{L_x,L_y}(t; P)\) and \(P_t^{\mathrm{B}} := \cF_{L_x,L_y}(t; P^{\mathrm{B}})\) be the rank-\(L_x L_y\) orthogonal lower-band projectors obtained by folding the rank-one Bloch projectors of Propositions~\ref{prop:fermion-frame} and~\ref{prop:boson-frame} onto the twisted \(L_x \times L_y\) torus.

\paragraph{Fermionic parent comparison.}
For any state \(\psi \in \cH_{L_x,L_y}\) and cell \(x \in \Lambda_{L_x,L_y}\), let \(a((P_t)_{(x,\alpha)}) := \sum_j (P_t)_{(x,\alpha), j}\, c_j\) denote the lower-band-projected annihilation mode at orbital \((x,\alpha)\), and define the discrete lattice pair-sample sum
\begin{equation}\label{eq:lattice-samples}
  S_t(\psi) := \sum_{x \in \Lambda_{L_x,L_y}}
    \frac{\norm{a((P_t)_{(x,1)})\, a((P_t)_{(x,0)})\,\psi}^2}{\gamma_0},
  \qquad
  \gamma_0 := \frac{(1 - p_1) p_1}{(967/1000)^2}.
\end{equation}
Because \(h(k) \ge 5(\Id - P(k))\) everywhere in the Brillouin zone (Proposition~\ref{prop:fermion-frame}(3)), the bare unprojected Hamiltonian \(H_{\mathrm{bare}}(t) := d\Gamma(\cF_{L_x,L_y}(t; h)) + V_{\mathrm{onsite}}\) controls both upper-band occupancy and lower-band pair coincidence simultaneously across all particle-number sectors:

\begin{lemma}[Unprojected fermionic energy comparison]\label{lem:parent-bound}
For every torus \(L_x, L_y \ge 1\), every twist \(t \in \R^2\), and every vector \(\psi \in \cH_{L_x,L_y}\) (without restriction on particle number),
\begin{equation}\label{eq:parent-bound}
  S_t(\psi) + 5\,\bigl\langle \psi,\, d\Gamma(\Id - P_t)\psi \bigr\rangle
  \le 7\,\bigl\langle \psi,\, H_{\mathrm{bare}}(t)\psi \bigr\rangle.
\end{equation}
\end{lemma}

Consequently, any zero-energy vector of \(H_{\mathrm{bare}}(t)\) must both lie completely in the lower band (\(d\Gamma(\Id - P_t)\psi = 0\)) and be annihilated by every lower-band on-site pair operator \(a((P_t)_{(x,1)}) a((P_t)_{(x,0)})\). Translating the lower-band Fock space to holomorphic sections on the auxiliary torus via the evaluation rows \(\theta_j(k_t; w)\) shows that, for \(L_x L_y = 3N > 36\), zero-energy vectors at particle number \(N\) correspond bijectively to antisymmetric holomorphic \(N\)-variable wavefunctions vanishing to third order along every coincidence diagonal \(w_r = w_s\) (equivalently, annihilated by the differentiated pair operator at every point) and obeying in each variable \(w\) the twisted torus quasi-periodicity
\begin{equation}\label{eq:quasi-period}
  f(\dots, w + u, \dots)
  = (-1)^{L_x L_y j_x j_y}\, \ee^{-\ii t \cdot j}\,
    \ee^{\lambda(\bar{u} w + \abs{u}^2/2)}\, f(\dots, w, \dots)
  \qquad (\forall\, j = (j_x, j_y) \in \Z^2)
\end{equation}
with \((u, \lambda) = (Z(L_x j_x, L_y j_y), 1)\).

\paragraph{Hard-core bosonic zero modes.}
In the hard-core boson model~\eqref{eq:KB-parent}, the matrix bound \(h^{\mathrm{B}}(k) \ge 2(\Id - P^{\mathrm{B}}(k))\) (Proposition~\ref{prop:boson-frame}(3)) lifts directly to the full spin space:
\begin{equation}\label{eq:bose-upper-cost}
  2\,\Bigl\langle \psi,\, \sum_{i,j} (\Id - P_t^{\mathrm{B}})_{ij}\, b_i^\dagger b_j \psi \Bigr\rangle
  \le \Bigl\langle \psi,\, \sum_{i,j} \bigl[\cF_{L_x,L_y}(t; h^{\mathrm{B}})\bigr]_{ij}\, b_i^\dagger b_j \psi \Bigr\rangle
\end{equation}
for every \(\psi \in \cH_{L_x,L_y}\). Because the hard-core constraint \(b_i^2 = 0\) is built directly into the operator algebra, no additional density-density interaction is required: on the canonical sector \(\cH_{L_x,L_y}^{(N)}\) (\(L_x L_y = 2N\), \(N \ge 3\)), a vector \(\psi\) satisfies \(K_{\mathrm{parent}}^{\mathrm{B}}(t)\psi = 0\) if and only if it lies in the lower-band hard-core subspace, which maps bijectively to symmetric holomorphic \(N\)-variable wavefunctions obeying~\eqref{eq:quasi-period} with \((u, \lambda) = (Z(2 L_x j_x, L_y j_y), 1/2)\) and vanishing to second order along every coincidence diagonal \(w_r = w_s\).

\subsection{Exact topological degeneracies via Vandermonde powers}\label{subsec:exact-degen}

As in the continuum torus theory of periodic Laughlin--Jastrow wavefunctions~\cite{HaldaneRezayi1985} and many-body magnetic translations~\cite{Haldane1985}, counting zeros along each variable using the torus quasi-periodicity~\eqref{eq:quasi-period} bounds the maximum filling of continuous zero modes at every particle number \(n \ge 2\), which transfers directly to the bare physical Hamiltonians (prior to introducing the chemical potential \(-\mu(\cN - N)\)): for fermions on any torus with \(L_x L_y = 3N > 36\), every overfilled sector \(n > N\) has trivial bare zero-energy kernel, while at \(n = N\) the zero-energy subspace \(\mathcal{V}_t^{\mathrm{F}} \subset \cH_{L_x,L_y}^{(N)}\) has dimension at most \(3\); for hard-core bosons on any torus with \(L_x L_y = 2N\) and \(N \ge 2\), every overfilled sector \(n > N\) has trivial bare zero-energy kernel, while at \(N \ge 3\) the zero-energy subspace \(\mathcal{V}_t^{\mathrm{B}} \subset \cH_{L_x,L_y}^{(N)}\) has dimension at most \(2\).

To prove exact equality \(\dim \mathcal{V}_t^{\mathrm{F}} = 3\) and \(\dim \mathcal{V}_t^{\mathrm{B}} = 2\) at every twist \(t \in \R^2\), we first construct a single nonzero holomorphic zero mode at zero twist (\(t = 0\)), transport it to arbitrary twist \(t \in \R^2\) by a magnetic translation, lift the transported state to the physical Hilbert space, and then apply the discrete center-of-mass Weyl magnetic-translation operators (whose commutation phase is a primitive cube root of unity for fermions and \(-1\) for bosons, forcing any nontrivial invariant subspace to have dimension divisible by \(3\) or \(2\), respectively):
\begin{itemize}
  \item For fermions (\(L_x, L_y \ge 1\)), we build an \(N\)-component holomorphic family with row-factor exponent coefficient \(1/3\) and evaluate its \(N \times N\) Slater determinant along equispaced horizontal substeps of spacing \(3a/L_y\) (\(z_j = w + j\cdot 3a/L_y\), \(j = 0, \dots, N-1\)). Pulling out nonzero row quasi-periodicity factors and column values reduces the determinant to a nonvanishing Vandermonde determinant of distinct \(N\)-th roots of unity (valid for every \(L_y \ge 1\)). Cubing this determinant produces a nonzero antisymmetric holomorphic wavefunction obeying~\eqref{eq:quasi-period} at \(t = 0\) with triple zeros at every coincidence; magnetic translation transports it to any twist \(t \in \R^2\), and for \(L_x L_y = 3N > 36\) lifting through the physical interpolation map produces a nonzero vector in \(\mathcal{V}_t^{\mathrm{F}}\).
  \item For hard-core bosons, evaluating the analogous holomorphic family on the horizontally doubled grid \((2 L_x, L_y, N)\) with row-factor exponent coefficient \(1/4\) and horizontal step \(4a/L_y\) yields a nonvanishing Vandermonde determinant (for every \(L_y \ge 1\)) whose \emph{square} is a nonzero symmetric holomorphic wavefunction obeying~\eqref{eq:quasi-period} at \(t = 0\) with double zeros at every coincidence; magnetic translation transports it to arbitrary twist \(t \in \R^2\) and, for \(L_x L_y = 2N\), \(N \ge 3\), lifts it to a nonzero vector in \(\mathcal{V}_t^{\mathrm{B}}\).
\end{itemize}

\begin{proposition}[Exact fixed-volume ground multiplets and spectral gaps]\label{prop:fixed-box}
\mbox{}
\begin{enumerate}
  \item \emph{Fermions (\(L_x L_y = 3N > 36\)).} There exist \(\mu_0, d > 0\) (depending on \(L_x, L_y\)) such that for every \(\mu \in (0, \mu_0]\) and every twist \(t \in \R^2\), the kernel of \(K_{\mathrm{parent}}(t)\) on \(\cH_{L_x,L_y}\) equals \(\mathcal{V}_t^{\mathrm{F}} \subset \cH_{L_x,L_y}^{(N)}\), has dimension \(3\), and has a spectral gap at least \(\mu d\) above \(0\) in both \(\cH_{L_x,L_y}\) and \(\cH_{L_x,L_y}^{(N)}\). Moreover, for any self-adjoint perturbation \(B\) with quadratic-form norm \(\abs{\langle v, Bv \rangle} \le \epsilon \norm{v}^2\), the lowest three eigenvalues of \(K_{\mathrm{parent}}(t) + B\) on \(\cH_{L_x,L_y}\) and of its compression \(P_N(K_{\mathrm{parent}}(t) + B)P_N\) on \(\cH_{L_x,L_y}^{(N)}\) (which coincides with the restriction when \([B, \cN] = 0\)) lie in \([-\epsilon, \epsilon]\) with gap at least \(\mu d - 2\epsilon\) above the third eigenvalue.
  \item \emph{Hard-core bosons (\(L_x L_y = 2N\), \(N \ge 3\)).} There exist \(\mu_0, d > 0\) (depending on \(L_x, L_y\)) such that for every \(\mu \in (0, \mu_0]\) and every twist \(t \in \R^2\), the kernel of \(K_{\mathrm{parent}}^{\mathrm{B}}(t)\) equals \(\mathcal{V}_t^{\mathrm{B}} \subset \cH_{L_x,L_y}^{(N)}\), has dimension \(2\), and has a spectral gap at least \(\mu d\) above \(0\) in both \(\cH_{L_x,L_y}\) and \(\cH_{L_x,L_y}^{(N)}\).
\end{enumerate}
\end{proposition}

At fixed volume, continuity of the Hamiltonian in \(t \in [0, 2\pi]^2\) and compactness of the twist torus give a positive lower bound on the finite-box comparison constant, which together with a chemical-potential transfer lemma yields Proposition~\ref{prop:fixed-box} without any thermodynamic estimate yet.

\needspace{5\baselineskip}
\subsection{Many-body Chern number and zero-rate Kubo response}\label{subsec:fixed-chern}

Extending the Chern-number formulation of the Hall conductance from filled bands~\cite{Thouless1982} to interacting systems on twisted tori~\cite{Niu1985,Avron1985} (see~\cite{Varnhagen1995} for the continuum Laughlin vector bundles), we select a basis of the finite-dimensional zero-twist quasi-periodic holomorphic space and transport it smoothly across boundary twists \(t \in \R^2\). This yields smooth global frames for \(\mathcal{V}_t^{\mathrm{F}}\) (rank \(3\)) and \(\mathcal{V}_t^{\mathrm{B}}\) (rank \(2\)), hence smooth \(2\pi\)-periodic orthogonal projectors \(Q_{\mathrm{parent}}(t)\) onto the physical zero eigenspaces independent of \(\mu \in (0, \mu_0]\). Under the \(2\pi\) twist shifts \(t \mapsto t + (2\pi, 0)\) and \(t \mapsto t + (0, 2\pi)\), the physical frames transform by explicit transition matrices whose winding around the boundary of \([0,2\pi]^2\) evaluates the Chern integral directly:
\begin{equation}\label{eq:parent-chern}
  C(Q_{\mathrm{parent}}) = \frac{1}{2\pi\ii} \int_{[0,2\pi]^2}
    \Tr\Bigl(Q_{\mathrm{parent}}(t)\bigl[\partial_x Q_{\mathrm{parent}}(t),\, \partial_y Q_{\mathrm{parent}}(t)\bigr]\Bigr)\,\dd t_x\,\dd t_y = 1.
\end{equation}
For the zero-energy ground space, the exponentially switched linear-response conductance at rate \(\eta > 0\) in state \(\rho\) (supported in \(Q\), i.e., \(Q\rho = \rho Q = \rho\)) is defined in units of \(e^2/h\) with currents \(A_d = -\partial_d K\) (\(d \in \{x,y\}\)) by
\begin{equation}\label{eq:switched-hall}
  \sigma_{\mathrm{sw}}(t, \rho; \eta)
  := -\frac{2\pi}{\eta} \Tr\!\Bigl(\rho\, Q \bigl[\partial_y A_x + A_x (K - \ii\eta)^{-1} A_y + A_y (K + \ii\eta)^{-1} A_x\bigr] Q\Bigr).
\end{equation}
Differentiating the identity \(K(t) Q(t) = 0\) twice cancels the \(O(\eta^{-1})\) pole identically, showing that as \(\eta \downarrow 0\) at fixed torus and twist, \(\sigma_{\mathrm{sw}}(t, \rho; \eta)\) converges to the Kubo conductance~\cite{Kubo1957}
\begin{equation}\label{eq:kubo-hall}
  \sigma_{\mathrm{Kubo}}(t, \rho)
  := \frac{2\pi}{\ii} \Tr\!\Bigl(\rho\,\bigl(A_x R_K^2 A_y - A_y R_K^2 A_x\bigr)\Bigr),
  \qquad
  R_K := (K + Q)^{-1} - Q.
\end{equation}
For the equal-weight state \(\rho_{\mathrm{eq}} = q^{-1} Q\) (\(q = 3\) for fermions, \(q = 2\) for bosons), \(\sigma_{\mathrm{Kubo}}(t, \rho_{\mathrm{eq}})\) coincides pointwise with \(\sigma_{\mathrm{eq}}(t) = \frac{2\pi}{q\ii}\Tr(Q[\partial_x Q, \partial_y Q])\). Integrating over \([0,2\pi]^2\) gives the exact finite-volume twist average
\begin{equation}\label{eq:exact-avg}
  \frac{1}{(2\pi)^2} \int_{[0,2\pi]^2} \sigma_{\mathrm{Kubo}}(t, \rho_{\mathrm{eq}})\,\dd t
  = \frac{C(Q_{\mathrm{parent}})}{q}
  = \begin{cases} 1/3 & \text{(fermions)}, \\ 1/2 & \text{(hard-core bosons)}. \end{cases}
\end{equation}

\subsection{Exponential Fourier decay and fixed-volume truncation}\label{subsec:fourier-tail}

Because the Bloch normalizers \(F(k)\) and \(F^{\mathrm{B}}(k)\) are real-analytic and uniformly positive (Propositions~\ref{prop:fermion-frame} and~\ref{prop:boson-frame}), the real-space hopping matrices \(\hat{h}(n)\) and \(\hat{h}^{\mathrm{B}}(n)\) decay exponentially in the taxicab norm \(\abs{n}_1 = \abs{n_x} + \abs{n_y}\):

\begin{proposition}[Exponential hopping decay and fixed-box truncation]\label{prop:local-tail}
For the fermionic Bloch symbol \(h(k)\), there exist constants \(r > 0\) and \(C > 0\) such that:
\begin{enumerate}
  \item for every \(i, j \in \{0,1\}\), the weighted series \(\sum_{n \in \Z^2} \ee^{r\abs{n}_1}\abs{\hat{h}_{ij}(n)}\) converges;
  \item for every \(s \le r\) and every cutoff \(R \in \Nat\),
  \[
    \sum_{i,j \in \{0,1\}} \sum_{\abs{n}_1 > R} \ee^{s\abs{n}_1}\abs{\hat{h}_{ij}(n)} \le C\,\ee^{-(r-s)R},
    \qquad
    \sup_{k \in \R^2} \abs{h_{ij}(k) - h_{R,ij}(k)} \le C\,\ee^{-rR};
  \]
  \item on every torus \(L_x, L_y \ge 1\), every cutoff \(R \in \Nat\), every twist \(t \in \R^2\), and every \(\mu \in \R\), \(N \in \Nat\), the truncation difference obeys the global quadratic-form bound
  \begin{equation}\label{eq:global-cut}
    \bigl\lvert \bigl\langle \psi,\, \bigl(K_R(t) - K_{\mathrm{parent}}(t)\bigr)\psi \bigr\rangle \bigr\rvert
    \le 4 L_x L_y C\, \ee^{-r R} \norm{\psi}^2.
  \end{equation}
\end{enumerate}
The same exponential Fourier decay holds for the hard-core boson symbol \(h^{\mathrm{B}}(k)\).
\end{proposition}

At any fixed volume \(L_x L_y = 3N > 36\), there exist \(\mu, \delta > 0\) and \(R_0 \in \Nat\) (chosen so that \(4 L_x L_y C \ee^{-r R_0} \le \delta/16\)) such that for every \(R \ge R_0\), every smooth \(2\pi\)-periodic self-adjoint charge-conserving perturbation \(B(t)\) of global form norm at most \(\delta/16\), and every \(\lambda \in [0,1]\), the linear interpolation \(K_\lambda(t) = K_{\mathrm{parent}}(t) + \lambda(K_R(t) - K_{\mathrm{parent}}(t) + B(t))\) keeps its lowest three levels inside \([-\delta/8, \delta/8]\) with gap at least \(3\delta/4\) above them in both ensembles, its Riesz spectral projector \(Q_\lambda(t)\) retains Chern number \(1\), and the full antisymmetric spectral sum
\begin{equation}\label{eq:rate-sum}
  \sigma_s(t) := \frac{2\pi}{q\ii} \sum_{i,j} \chi_{\mathrm{occ}}(i)\,
    \frac{(A_x)_{ij}(A_y)_{ji} - (A_y)_{ij}(A_x)_{ji}}{(E_j - E_i)^2 + s^2}
\end{equation}
(where \(\chi_{\mathrm{occ}}(i) = 1\) for the \(q\) lowest eigenstates and \(0\) otherwise, including all intracluster pairs) obeys \(\lim_{s \downarrow 0} \sigma_s(t) = \sigma_{\mathrm{eq}}(t)\) at every \(t\), with exact finite-box twist average \(1/3\). Notice, however, that~\eqref{eq:global-cut} grows linearly with the volume \(L_x L_y\), so this global-norm estimate requires a logarithmically growing cutoff \(R_0\) to guarantee the stated accuracy. Removing this volume dependence is the task of Sections~\ref{sec:uniform} and~\ref{sec:stability}.

\section{Contact Positivity and Uniform Parent Gaps}\label{sec:uniform}

To replace the fixed-volume gap of Proposition~\ref{prop:fixed-box} by a volume-uniform gap independent of torus size, we bound the continuous differentiated-pair contact form by discrete lattice samples plus the particle-number deficit \((N - \cN)_+\). The core analytic obstacle is a four-body exchange inequality at finite particle density, which we close via exact integer positivity certificates verified inside Lean's kernel together with a selective unnormalized pair-removal scheme.

\subsection{Continuous contact form and finite-density sampling}\label{subsec:sampling-setup}

On the twisted \(L_x \times L_y\) torus, define the rescaled physical evaluation row \(\rho_t : (\Lambda_{L_x,L_y} \times \{0,1\}) \times \C \to \C\) by
\begin{equation}\label{eq:eval-row}
  \rho_t\bigl((x,\alpha); w\bigr)
  := \frac{\sqrt{967/1000}}{L_x L_y} \sum_{k \in \Lambda_{L_x,L_y}}
     \ee^{\ii(k_{t,x} x_1 + k_{t,y} x_2)}\, F(k_t)^{-1}\, c_\alpha\, \theta_\alpha(k_t; w),
\end{equation}
where \(c_0 = \sqrt{1 - p_1}\) and \(c_1 = \sqrt{p_1}\). Writing \(T_{L_x,L_y} = [0, a L_x] \times [0, \frac{a\sqrt{3}}{2} L_y] \subset \C\) for the fundamental domain of the auxiliary torus and \(a(\rho_t(z)) = \sum_i \rho_t(i; z) c_i\), the continuous differentiated-pair contact energy of a state \(\psi \in \cH_{L_x,L_y}\) is
\begin{equation}\label{eq:cont-sample}
  \mathcal{C}_t(\psi) := \frac{2}{\pi} \int_{T_{L_x,L_y}} \ee^{-2\abs{z}^2}\,
    \bigl\lVert a\bigl(\rho_t(z)\bigr)\, a\bigl(\partial_z \rho_t(z)\bigr)\,\psi \bigr\rVert^2\,\dd^2 z.
\end{equation}
Define also the positive-part particle-number deficit
\begin{equation}\label{eq:deficit}
  X_N(\psi) := \sum_{s \subseteq \Lambda_{L_x,L_y} \times \{0,1\}} (N - \abs{s})_+\, \abs{\psi(s)}^2,
\end{equation}
which vanishes identically on the canonical sector \(\cH_{L_x,L_y}^{(N)}\) and on all overfilled sectors \(\abs{s} \ge N\).

\begin{theorem}[Uniform finite-density sampling inequality]\label{thm:uniform-sampling}
There exist universal constants \(C \ge 1\) and \(m_0 \in \Nat\) such that for every torus with \(L_x \ge m_0\), \(L_y \ge m_0\), and \(L_x L_y = 3N\), every twist \(t \in \R^2\), and every lower-band state \(\psi \in \cH_{L_x,L_y}\) satisfying \(a((\Id - P_t)_i)\psi = 0\) for all orbitals \(i\) (including arbitrary superpositions across particle-number sectors),
\begin{equation}\label{eq:uniform-sampling}
  \mathcal{C}_t(\psi) \le C\bigl(S_t(\psi) + X_N(\psi)\bigr).
\end{equation}
\end{theorem}

\subsection{Exact integer three- and four-body contact certificates}\label{subsec:certificates}

The continuous contact form~\eqref{eq:cont-sample} vanishes on the exact Laughlin-like ground triplet, whereas the discrete lattice sum \(S_t(\psi)\) samples the differentiated pair only at the discrete lattice points \(Z(n)\). Comparing \(\mathcal{C}_t(\psi)\) against \(S_t(\psi)\) on a single particle pair while keeping the remaining particles in the background requires controlling three-body and four-body exchange contractions generated when normal-ordering a local pair test against a shifted reference pair.

\paragraph{Fermionic 18-row certificate.}
Expressing the shifted pair test in local relative-angular-momentum Taylor modes around the contact center yields polynomial coefficients \(I_3(z, T, p) = [X^p](X - 2)^z (X + 1)^{T-z}\) for three-body exchange channels and \(K_4(d, T, 2h+1, p, j)\) (products of binomial difference coefficients \([X^p](X-1)^a(X+1)^b\)) for four-body antisymmetric contact channels at odd relative angular momenta \(r = 2h+1\). Choosing 18 legal integer-scaled rows (denominator \(10^{10}\), degree bounds \(t \le 8\), \(i \le 9\), \(t + i \ge 2\), \(p \le \min(8, t+i)\), \(t + i - p \le 9\), with strictly ascending block indices \(i\) and within-block \(p\)) yields an exact integer verification of all finite-degree channels. Writing \(D_0 := 4^{26}\cdot 26!\cdot 10^{20}\) and \(U_h^{\mathrm{F}}(d) := 2^{2h+1}\binom{d}{2h+1}\), the integer-scaled four-body matrix at degree \(1 \le d \le 26\) has entries
\begin{equation}\label{eq:cert-Q}
  (Q_d^{\mathrm{F}})_{hg} = +C_{hg}^{\mathrm{F}}(d)\, U_h^{\mathrm{F}}(d)\, U_g^{\mathrm{F}}(d)
    + \delta_{hg}\, \alpha_h^{\mathrm{F}} D_0\, d!\, U_h^{\mathrm{F}}(d),
\end{equation}
where \(C_{hg}^{\mathrm{F}}(d)\) is the exact integer four-body exchange matrix built from the coefficients \(K_4\) summed over legal block pairs with \(T = t + i + j \ge d\) and factorial weights \(2^{1 + t + 2(26-T)}\, t!\, 26!/(T - d)!\), with diagonal shift coefficients \(\alpha_0^{\mathrm{F}} = 198001/100000\) and \(\alpha_h^{\mathrm{F}} = 1/100000\) for \(h > 0\) (and analytic recovery scale \([2 \cdot 4^d D_0 (d!)^2]^{-1}\)):

\begin{theorem}[Fermionic integer contact positivity certificate]\label{thm:fermion-cert}
There exists an explicit list of 18 legal integer rows obeying:
\begin{enumerate}
  \item \emph{Exchange budget and CAR contraction bound:} the normalized squared amplitude sum satisfies \(\eta < 890020 / 10^6 < 1\), and the normalized CAR contraction weight satisfies \(M_{\mathrm{CAR}} < 161\).
  \item \emph{Three-body strict positivity:} across all 15 nonzero channels \(z \in \{2, 4, 5, \dots, 17\}\) (excluding the three zero-mode channels \(z = 0, 1, 3\)), the signed three-body exchange margin is strictly positive and bounded below by \(1943696 \times 10^{-12}\).
  \item \emph{Four-body antisymmetric image positivity:} for every total relative degree \(1 \le d \le 26\), let \(\mathcal{S}_d \subset \R^{\lfloor(d+1)/2\rfloor}\) be the linear span of the antisymmetric four-particle contact vectors obtained by summing the six pair choices with Koszul permutation signs over all \(0 \le a < b < c < e\) with \(a+b+c+e = d+1\). Then the exact integer-scaled four-body quadratic form \(Q_d^{\mathrm{F}}\) in~\eqref{eq:cert-Q} satisfies
  \begin{equation}\label{eq:cert-four}
    x^\top Q_d^{\mathrm{F}} x \ge 0 \qquad (\forall\, x \in \mathcal{S}_d,\ \forall\, d \in \{1, \dots, 26\}).
  \end{equation}
\end{enumerate}
\end{theorem}

The full-space form \(Q_d^{\mathrm{F}}\) is indefinite for degrees \(8 \le d \le 20\). Rather than claiming full-space positivity, the certificate supplies exact integer witness vectors \(v \in \mathcal{S}_d^\perp\), verifies orthogonality against every four-particle Slater tuple, adds a positive integer Gram penalty \(\sum c_v v v^\top\) that renders the augmented form positive definite, and certifies strict diagonal dominance of the exact integer residual after subtracting a rounded rational \(LDL^\top\) factor. In addition, the retained low-degree pair weights \(w_p = 1 - 4(1 - (255/256)^{p+1})^4\) satisfy \(\sum_{p=0}^{72} w_p \binom{p}{d} 2^{-(p+1)} > 990307/10^6\) for all \(0 \le d \le 25\), while the four-body exchange degrees are finite (\(T = t + i + j \le 26\)). Analytic telescoping bounds on polynomial-geometric series \(\frac{3}{2}(3z-1)(z+1)^k 2^{-z}\) control the infinite three-body odd-exchange tail (\(z = 19, 21, \dots\), with an additional high-channel budget for \(z \ge 67\)), and geometric-series bounds on Gaussian shells \(16 n \ee^{-64 n^2}\) control all periodic torus images uniformly in twist once \(\min(L_x, L_y) \ge 64\).

\paragraph{Hard-core bosonic 12-row symmetric certificate.}
For hard-core bosons at \(\nu = 1/2\), the contact channels are symmetric rather than antisymmetric, with even relative angular momenta \(r = 2h\) and weights \(U_h^{\mathrm{B}}(d) = 2^{2h}\binom{d}{2h}\). An explicit 12-row legal integer witness (denominator \(10^{10}\), \(t \le 5\), \(i \le 6\), \(p \le \min(5, t+i)\), \(t + i - p \le 6\), strictly ascending block indices \(i\) and within-block \(p\)) satisfies \(\eta^{\mathrm{B}} < 601/1000 < 1\) and strictly positive three-body margins at least \(2724693 \times 10^{-12}\) across all 11 nonzero channels \(z \in \{0, 2, 3, \dots, 11\}\) (excluding the bosonic zero-mode channel \(z = 1\)). For every degree \(0 \le d \le 17\), every symmetric four-body contact vector \(x\) obtained by summing the six pair choices satisfies two universal linear collision identities:
\[
  \sum_{h} (2d - 6h)\, 2^{2h}\binom{d}{2h}\, x_h = 0,
  \qquad
  d \text{ odd} \implies x_0 = 0.
\]
The integer-scaled symmetric four-body form \((Q_d^{\mathrm{B}})_{hg} = -C_{hg}^{\mathrm{B}}(d)\, U_h^{\mathrm{B}}(d)\, U_g^{\mathrm{B}}(d) + \delta_{hg}\alpha_h^{\mathrm{B}} D_0\, d!\, U_h^{\mathrm{B}}(d)\) (with \(C_{hg}^{\mathrm{B}}(d)\) defined by the analogous bosonic exchange sum using the same factorial weights \(2^{1+t+2(26-T)} t! 26!/(T-d)!\), and diagonal shift coefficients \(\alpha_0^{\mathrm{B}} = 32001/20000\), \(\alpha_h^{\mathrm{B}} = 1/20000\) for \(h > 0\)) is certified nonnegative on the symmetric image across all 18 degrees \(0 \le d \le 17\) via exact integer Gram remainders.

\subsection{Selective unnormalized pair removal and uniform parent gaps}\label{subsec:uniform-gaps}

On a finite-density state \(\psi\), a naive conditional expectation over remaining particles after removing a contacting pair would require a uniform lower bound on the local pair density in rare regions. We avoid any conditional division by keeping \emph{unnormalized} post-removal branches (including zero-weight branches) throughout a finite sequence of local detector tests. Writing \(A_t(\psi) = \langle \psi, d\Gamma(\Id - P_t)\psi \rangle + \mathcal{C}_t(\psi)\) for the upper-band occupancy plus continuous contact, \(Y_t(\psi) = \langle \psi, d\Gamma(\Id - P_t)\psi \rangle + S_t(\psi)\) for the upper-band occupancy plus discrete lattice samples, and
\begin{equation}\label{eq:signed-deficit}
  D_N(\psi) := \bigl\langle \psi,\, (N - \cN)\psi \bigr\rangle
             = X_N(\psi) - \bigl\langle \psi,\, (\cN - N)_+ \psi \bigr\rangle
\end{equation}
for the signed particle-number deficit, the contact certificates and unnormalized pair-removal transfer yield volume- and twist-uniform constants \(k > 0\) and \(C > 0\) such that
\begin{equation}\label{eq:tilt-ineq}
  k\, A_t(\psi) \le D_N(\psi) + C\, Y_t(\psi)
\end{equation}
for every state \(\psi \in \cH_{L_x,L_y}\) on all sufficiently large tori \(L_x, L_y \ge m_0\) with \(L_x L_y = 3N\) (no aspect-ratio bound is required). Since \(D_N(\psi) \le X_N(\psi)\), restricting~\eqref{eq:tilt-ineq} to lower-band states proves Theorem~\ref{thm:uniform-sampling}.

On the orthogonal complement \((\mathcal{V}_t^{\mathrm{F}})^\perp\), the auxiliary form \(A_t(\psi)\) alone vanishes on the vacuum and on deficient-charge zero modes; adding the signed chemical-potential penalty produces the uniform auxiliary gap
\begin{equation}\label{eq:aux-gap}
  A_t(\psi) + \beta D_N(\psi) \ge \beta \norm{\psi}^2
  \qquad (\forall\, \psi \in (\mathcal{V}_t^{\mathrm{F}})^\perp)
\end{equation}
for a uniform constant \(\beta > 0\) (which simultaneously penalizes deficient sectors via \(D_N > 0\) and overfilled sectors \(n > N\) via the linear overfilling lower bound \(A_t(\psi) \ge \beta(n - N + 1)\norm{\psi}^2\)). Combining~\eqref{eq:tilt-ineq} with Lemma~\ref{lem:parent-bound} (\(Y_t(\psi) \le 7\langle \psi, H_{\mathrm{bare}}(t)\psi\rangle\)) gives, at chemical potential \(\mu_0 = (1 + k\beta)/(7C)\),
\[
  \bigl\langle \psi,\, K_{\mathrm{parent}}(t; \mu_0)\psi \bigr\rangle
  \ge \frac{k}{7C}\bigl(A_t(\psi) + \beta D_N(\psi)\bigr)
  \ge \mu_0 d \norm{\psi}^2
  \qquad (\forall\, \psi \in (\mathcal{V}_t^{\mathrm{F}})^\perp),
\]
with \(d = k\beta/(1 + k\beta)\). Writing \(K_{\mathrm{parent}}(t; \mu) = (\mu/\mu_0) K_{\mathrm{parent}}(t; \mu_0) + (1 - \mu/\mu_0) H_{\mathrm{bare}}(t)\) and using \(H_{\mathrm{bare}}(t) \ge 0\) extends the gap \(\mu d\) across the full interval \((0, \mu_0]\) in both ensembles, establishing Theorem~\ref{thm:main-parent}(2) for fermions. The exact parallel bosonic canonical-contact and detector comparison yields Theorem~\ref{thm:main-parent}(2) for hard-core bosons (with \(\mu_0 = 1/(2b)\) and \(d = 1/(25b)\) for the uniform bosonic penalty constant \(b \ge 1\)).

As an immediate consequence of Proposition~\ref{prop:local-tail}(3) and Theorem~\ref{thm:main-parent}(2), truncating the fermionic hopping at logarithmic range \(r R \ge b_0 + \log(L_x L_y/\epsilon)\) keeps the global truncation norm below \(\epsilon \in (0, \delta/16]\):

\begin{corollary}[Logarithmic-range uniform gap and Hall average]\label{cor:log-hall}
There exist \(\mu, \delta, r > 0\), \(b_0 \in \R\), and \(m_0 \in \Nat\) such that for every \(L_x, L_y \ge m_0\) with \(L_x L_y = 3N\), every \(\epsilon \in (0, \delta/16]\), every \(R \in \Nat\) obeying \(b_0 + \log(L_x L_y/\epsilon) \le r R\), every smooth \(2\pi\)-periodic self-adjoint charge-conserving perturbation \(B(t)\) of global form norm at most \(\epsilon\), and every \(\lambda \in [0,1]\), the interpolated Hamiltonian \(K_{\mathrm{parent}}(t) + \lambda(K_R(t) - K_{\mathrm{parent}}(t) + B(t))\) has lowest three levels in \([-2\epsilon, 2\epsilon]\) with gap at least \(\delta - 4\epsilon\) in both ensembles, Chern number \(1\), zero-rate limit \(\sigma_s(t) \to \sigma_{\mathrm{eq}}(t)\), and exact finite-box twist average \(1/3\).
\end{corollary}

Eliminating the logarithmic growth of \(R\) with \(L_x L_y\) and replacing global form norm by volume-independent local cell norm is the goal of Section~\ref{sec:stability}.

\section{Dissipative Cooling and Fixed-Range Stability}\label{sec:stability}

The spectral-gap stability theorems in~\cite{Bravyi2010,Bravyi2011,Michalakis2013,Nachtergaele2022} assume a strictly finite-range frustration-free parent Hamiltonian. By contrast, our unprojected parent Hamiltonians \(K_{\mathrm{parent}}(t)\) and \(K_{\mathrm{parent}}^{\mathrm{B}}(t)\) have exponentially decaying hoppings, contain an unprojected dispersive upper band, and are not sums of commuting or locally frustration-free projectors in the lattice orbital basis. To prove a volume-uniform gap at a \emph{fixed} finite hopping range \(R \ge R_0\) under arbitrary local perturbations \(W \in \mathcal{L}_\alpha(r, \epsilon)\), we combine four ingredients: (1) exponential local indistinguishability of the unprojected parent, (2) a local dissipative cooling semigroup relaxing the auxiliary contact operator (acting directly on the physical Fock space for fermions, and via a bounded-occupancy extension mapped back to the physical spin space for hard-core bosons), (3) hole-rank counting and local replacement yielding volume-uniform relative form bounds, and (4) quasi-adiabatic spectral flow followed by iterated finite-time averaging and mean-energy recentering.

\subsection{Exponential local indistinguishability of the unprojected parent}\label{subsec:parent-blind}

On a torus of bounded aspect ratio \(\max(L_x, L_y) \le \kappa \min(L_x, L_y)\) (\(\kappa \ge 1\)), magnetic translation meshes on the exact ground multiplet and local CAR screening show that no local observable supported inside a disk of linear radius \(\rho m\) (\(m = \min(L_x, L_y)\)) can distinguish states in the unprojected parent ground space:

\begin{theorem}[Local indistinguishability of the unprojected parent]\label{thm:parent-blind}
For every \(\kappa \in \R\), there exist \(\mu_0, \rho, a > 0\) and \(m_0 \in \Nat\) such that for every torus with \(m = \min(L_x, L_y) \ge m_0\), \(\max(L_x, L_y) \le \kappa m\), and \(L_x L_y = 3N\), every \(\mu \in (0, \mu_0]\), and every twist \(t \in \R^2\), letting \(Q = P_{\ker K_{\mathrm{parent}}(t)}\) be the rank-\(3\) orthogonal ground projector, one has for every cell \(x \in \Lambda_{L_x,L_y}\) and every observable \(O \in \cA_x^{\mathrm{F}}(\rho m)\),
\begin{equation}\label{eq:parent-blind}
  \left\lVert Q O Q - \frac{1}{3}\Tr(Q O)\, Q \right\rVert \le 2\,\ee^{-a m} \norm{O}.
\end{equation}
\end{theorem}

The parallel bound with \(1/2\) replacing \(1/3\) holds for the rank-\(2\) ground projector of the untruncated hard-core boson parent \(K_{\mathrm{parent}}^{\mathrm{B}}(t)\) against all local spin observables \(O \in \cA_x^{\mathrm{B}}(\rho m)\).

\subsection{Local dissipative cooling and hole-rank replacement}\label{subsec:cooling}

Let \(H_{\mathrm{aux}}(t) \ge 0\) denote the fermionic auxiliary unprojected operator (combining upper-band occupancy with the localized pair-contact penalty), whose kernel consists precisely of \(\mathcal{V}_t^{\mathrm{F}}\) (at filling \(N\)) together with deficient-charge zero modes (at particle numbers \(n < N\)). To compare a family of stretched-exponentially localized observables \(Y_x\) against \(K_{\mathrm{parent}}(t)\) uniformly in volume, we construct an explicit local Lindblad cooling channel \(\mathcal{P}_s = \ee^{s \mathcal{L}_t}\) (\(s \ge 0\)):
\begin{itemize}
  \item \emph{Local jump operators and uniform relaxation.} In the fermionic model, \(\mathcal{P}_s\) acts directly on observables of the physical two-orbital Fock space: each jump combines a quasi-local upper-band detection (removing one particle) or pair-contact detection (removing two particles) at a cell \(x\) with a local auxiliary removal operator. Across all sufficiently large tori \(L_x, L_y \ge m_0\), all twists \(t\), and all initial charges, the Heisenberg semigroup satisfies a uniform light-cone estimate (cf.~\cite{Poulin2010} for Markovian dynamics) together with an auxiliary spectral lower bound \(1/200\) and exponential relaxation at explicit rate \(1/400\):
  \begin{equation}\label{eq:cooling-relax}
    0 \le \bigl\langle \psi,\, \mathcal{P}_s(H_{\mathrm{aux}}(t))\psi \bigr\rangle
      \le \ee^{-s/400}\, \bigl\langle \psi,\, H_{\mathrm{aux}}(t)\psi \bigr\rangle,
  \end{equation}
  while the induced particle-number loss cost is bounded above by \(400(K + 2) \langle \psi, H_{\mathrm{aux}}(t)\psi \rangle\) uniformly in \(s \ge 0\) and volume. For hard-core bosons, physical spin states are embedded into a bounded-occupancy extension space on which the cooling semigroup is constructed (with auxiliary spectral bound \(1/100\), initial relaxation rate \(1/200\), and loss cost bounded by the buffer factor divided by \(1/100 - 1/200\) times the spin cost, later relaxed on the extension space to \(1/200\) and \(1/400\) for downstream estimates) and read back onto the physical spin space.
  \item \emph{Hole-rank counting and local replacement.} In both models, deficient-charge zero-mode subspaces \(\mathcal{V}_n \subset \ker H_{\mathrm{aux}}(t)\) at particle number \(n < N\) satisfy the dimension bound \(\dim \mathcal{V}_n \le (L_x L_y)^{3(N-n)}\). To bound cumulative local detector demand and expectation deviations \emph{linearly} in the hole deficit \(N - n\), sparse detector configurations are controlled directly by localized zero-space motion. For dense configurations on a detector set \(S\), local replacement inside a surrounding box initially incurs an explicit perimeter cost \(E_{\mathrm{replacement}} \le \mu(N-n) + 4(C/r)(L_x + L_y)\), yielding an intermediate estimate \(\abs{S} \le P\ell^{16}((N-n) + (L_x + L_y))\); in the dense regime \(P\ell^{16}(L_x + L_y) \le \abs{S}/2\), so the perimeter term is absorbed into the left-hand side to produce a purely linear-in-\((N-n)\) bound. At bounded aspect ratio \(\max(L_x, L_y) \le \kappa m\), this establishes the following \emph{hole-counting test} at degree \(p\) and constant \(Z \ge 0\) (specifically for \(p = q + 8\) with an explicit large threshold \(q \ge 2048 \cdot 2051\) and an existential constant \(Z \ge 0\)): for every \(n < N\), every \(v \in \mathcal{V}_n\), every \(\ell \ge 1\), \(M \ge 0\), and every family \(\{Y_x\}\) of charge-conserving operators with \(Y_x \in \cA_x^{\mathrm{F}}(\ell^2)\) and \(\norm{Y_x} \le M\), setting \(T = \sum_{x \in \Lambda_{L_x,L_y}} Y_x\),
  \begin{equation}\label{eq:hole-test}
    \left\lvert \operatorname{Re}\!\left(
      \langle v, T v \rangle - \frac{\norm{v}^2}{3}\Tr\!\bigl(P_{\mathcal{V}_N} T\bigr)
    \right) \right\rvert
    \le Z(N - n)\norm{v}^2 \ell^p M.
  \end{equation}
\end{itemize}

Combining the cooling semigroup~\eqref{eq:cooling-relax}, the finite-speed light cone, and the hole-counting test~\eqref{eq:hole-test} yields a volume-uniform relative form bound on the full Hilbert space:

\begin{proposition}[Volume-uniform relative form bound]\label{prop:relative}
There exist \(\mu_0 > 0\) and \(m_0 \in \Nat\) such that for every stretched-exponential decay rate \(\nu > 0\), every integer degree \(q \ge 10\), and every constant \(Z \ge 0\), there exists \(C \ge 0\) with the following property. On every torus with \(L_x, L_y \ge m_0\) and \(L_x L_y = 3N\), every twist \(t \in \R^2\), and every \(\mu \in (0, \mu_0]\), let \(V \subset \cH_{L_x,L_y}\) be a subspace, and let \(\{Y_x\}_{x \in \Lambda_{L_x,L_y}}\) be a family of self-adjoint operators annihilating \(V\) (i.e., \(Y_x \phi = 0\) for all \(\phi \in V\)) with scale \(\ell \ge 1\) and norm bound \(\norm{Y_x} \le M\) such that for every \(z \ge \ell\) there exists a charge-conserving local approximation \(Y_{x,z} \in \cA_x^{\mathrm{F}}(z^2)\) obeying \(\norm{Y_x - Y_{x,z}} \le M \ee^{-\nu(z-\ell)}\). Then for every state \(\psi \in \cH_{L_x,L_y}\),
\begin{equation}\label{eq:relative-form}
  \left\lvert \sum_{x \in \Lambda_{L_x,L_y}} \langle \psi, Y_x \psi \rangle \right\rvert
  \le \frac{C}{\mu}\, \ell^{q+8} M\, \bigl\langle \psi, K_{\mathrm{parent}}(t)\psi \bigr\rangle,
\end{equation}
unconditionally when \(V = \ker H_{\mathrm{aux}}(t)\), and when \(V = \mathcal{V}_t^{\mathrm{F}}\) provided the hole-counting test~\eqref{eq:hole-test} holds at degree \(p = q+8\) and constant \(Z\).
\end{proposition}

At bounded aspect ratio \(\max(L_x, L_y) \le \kappa m\), the hole-counting hypothesis for \(V = \mathcal{V}_t^{\mathrm{F}}\) is discharged for the large degree \(q\) used in the fixed-range bootstrap. The hard-core boson proof executes the parallel architecture via the bounded-occupancy cooling extension, spin-space readback, and bosonic hole-rank replacement.

\subsection{Fixed finite hopping range and exponential precision}\label{subsec:fixed-range}

To transition from the untruncated parent \(K_{\mathrm{parent}}(t)\) to a fixed finite hopping range \(R \ge R_0\) plus a local perturbation \(W \in \mathcal{L}_\alpha(r, \epsilon)\), we decompose the hopping tail beyond taxicab radius \(R\) into stretched-exponentially localized cell terms whose cell norm decays exponentially in \(R\). Choosing \(R_0 \in \Nat\) large enough (independently of \(L_x, L_y\)) spends a fixed fraction of the local perturbation budget on \(K_R(t) - K_{\mathrm{parent}}(t)\), leaving an open volume-independent local perturbation ball \(\epsilon = \epsilon(r) > 0\) for arbitrary finite-range perturbations \(W \in \mathcal{L}_\alpha(r, \epsilon)\).

Along the linear interpolation \(K_\lambda(t) = K_{\mathrm{parent}}(t) + \lambda(K_R(t) - K_{\mathrm{parent}}(t) + W(t))\) (\(\lambda \in [0, 1]\)), we integrate the quasi-adiabatic spectral flow generator \(\mathcal{D}_\lambda\) constructed from filtered Heisenberg evolution~\cite{Hastings2005,Bachmann2012} using a sub-exponential weight function. Applying Proposition~\ref{prop:relative} to the dressed perturbation along the flow closes a bootstrap that preserves a uniform coarse gap scale \(\delta := \mu d_{\mathrm{coarse}}\) across all \(\lambda \in [0, 1]\), initially with a stretched-exponential cluster half-width \(\eta_{\mathrm{str}} = \ee^{-b\sqrt{m}} \le \delta/128\) (so \(E_{q+1} \ge c(t) + \delta\), \(E_q - E_1 \le 2\eta_{\mathrm{str}}\), and \(E_{q+1} - E_q \ge \delta - \eta_{\mathrm{str}} \ge \frac{127}{128}\delta\)), establishing the fixed-range gap, smooth occupied projector, Chern number \(1\), zero-rate limit, and exact twist average \(1/3\) or \(1/2\).

Because \(K_\lambda(t)\) retains an exponentially decaying parent tail for \(\lambda < 1\) (strict finite range holds at \(\lambda = 1\)), upgrading the stretched-exponential half-width and coarse local indistinguishability to full exponential decay in \(m = \min(L_x, L_y)\) uses Lieb--Robinson bounds~\cite{LiebRobinson1972,HastingsKoma2006} for the exponentially localized distributed interaction along the entire path:
\begin{enumerate}
  \item \emph{Iterated finite-time averaging.} Starting from the coarse gap scale \(\delta = \mu d_{\mathrm{coarse}}\) and coarse local indistinguishability on disks of radius \(\rho m\), we iterate the finite-time Heisenberg average of fixed duration \(16/\delta\) across \(n = \lfloor k m \rfloor\) steps. For any test operator \(A\), each step suppresses out-of-band leakage by a factor \(1/4\) (overall leakage \(\le 4^{-n}\norm{A}\)), while controlling occupied-block recovery by a factor \(2^n\).
  \item \emph{Exponential local indistinguishability.} Balancing the \(4^{-n}\) leakage suppression and \(2^n\) recovery factor against the Lieb--Robinson spread of the distributed interaction amplifies coarse local indistinguishability on radius \(\rho m\) to full exponential accuracy \(2\ee^{-am}\) on the contracted linear radius \((\rho/16) m\).
  \item \emph{Mean-energy recentering.} Testing the local terms of \(K_\lambda(t)\) against the exponentially indistinguishable occupied projector \(Q_\lambda(t)\) and recentering at the multiplet mean energy \(c(t)\) weakens the gap constant from \(\delta\) to the final gap scale \(\mu d := \delta/2\) (i.e., \(d = d_{\mathrm{coarse}}/2\)) while reducing the cluster half-width from \(\ee^{-b\sqrt{m}}\) to \(\eta = \ee^{-b m}\) (full width \(E_q - E_1 \le 2\eta\), excitation threshold \(E_{q+1} \ge c(t) + \mu d\), and actual level separation \(E_{q+1} - E_q \ge \mu d - \eta \ge \frac{127}{128}\mu d\)) simultaneously in full Fock/spin space and in the canonical charge sector \(\cH_{L_x,L_y}^{(N)}\), proving Theorem~\ref{thm:main-structural}(3).
\end{enumerate}

\begin{remark}[Two distinct orders of quantifiers]\label{rem:quant-order}
Theorem~\ref{thm:main-structural}(3) holds along the entire interpolation \(\lambda \in [0,1]\) for \emph{any} smooth \(2\pi\)-periodic self-adjoint charge-conserving perturbation family \(W(t) \in \mathcal{L}_{\mathrm{F}}(r, \epsilon)\), with \(m_0\) and \(R_0\) chosen before \(r\) and \(R \ge R_0\), because only the per-twist local norm bound enters the spectral flow and iterated finite-time averaging. By contrast, controlling the \emph{pointwise} curvature deviation \(\norm{B(t) - \nu Q(t)}\) and finite-switching-rate error at every twist requires controlling twist derivatives \(\partial_x K, \partial_y K\) locally, which is why Theorems~\ref{thm:main-fermion} and~\ref{thm:main-boson} specialize to charge-threaded families \(W \in \mathcal{T}_\alpha(r, \epsilon)\) and fix \(R \ge R_0\) before choosing the finite-rate constant \(C\) and box threshold \(m_0\).
\end{remark}

\section{Pointwise Curvature and Coherent Hall Response}\label{sec:response}

At fixed finite volume, any ground-state splitting inside the occupied triplet or doublet separates two regimes in our Hall linear-response bounds: the equal-weight trace over the occupied multiplet converges smoothly to \(\sigma_{\mathrm{eq}}(t)\) as the switching rate \(s \downarrow 0\) (with exact finite-box twist average \(\nu\) and exponentially accurate pointwise values), whereas for arbitrary coherent superpositions inside the multiplet our operator bound degrades once \(s\) falls below \(\sqrt{\zeta} = \ee^{-am/2}\) (where \(\zeta = \ee^{-am}\) is the curvature-response exponential scale, with \(a < b\)), leaving individual split states unconstrained at fixed volume as \(s \downarrow 0\). This section establishes the canonical-sector lift, exponential pointwise flatness of the compressed Berry curvature, quantitative finite-rate operator bounds separating these two regimes, and explicit square-torus sequences achieving simultaneous thermodynamic and adiabatic convergence.

\subsection{Canonical-sector lift of the finite-rate response operator}\label{subsec:charge-lift}

Let \(K(t)\) be a smooth \(2\pi\)-periodic charge-conserving self-adjoint Hamiltonian family whose rank-\(q\) (\(q \in \{2,3\}\)) occupied spectral projector \(Q(t)\) onto the \(q\) lowest eigenvalues lies entirely inside the canonical sector \(\cH_{L_x,L_y}^{(N)}\). For any switching rate \(s > 0\), recall the exponentially damped Laplace-Heisenberg transform \(J_s(A) = \int_0^\infty \ee^{-s\tau} \ee^{-\ii\tau K} A \ee^{\ii\tau K}\,\dd\tau\) and the antisymmetric occupied response operator~\eqref{eq:intro-Sigma},
\[
  \Sigma_s(t) = \frac{2\pi}{\ii} \frac{1}{2s}\,
    Q(t)\bigl([A_x(t), J_s(A_y(t))] - [A_y(t), J_s(A_x(t))]\bigr) Q(t),
\]
where \(A_d(t) = -\partial_d K(t)\) (\(d \in \{x,y\}\)).

Because \([K(t), \cN] = 0\) identically in \(t\), differentiating with respect to \(t_x\) and \(t_y\) preserves charge conservation: \([A_x(t), \cN] = [A_y(t), \cN] = 0\). Consequently, the orthogonal projection \(P_N\) onto \(\cH_{L_x,L_y}^{(N)}\) commutes with \(K(t)\), \(\ee^{\pm\ii\tau K(t)}\), \(A_x(t)\), \(A_y(t)\), and \(J_s(A_d(t))\), while satisfying \(P_N Q(t) = Q(t) P_N = Q(t)\). Therefore \(\Sigma_s(t)\) is strictly block-diagonal with zero action on \((\cH_{L_x,L_y}^{(N)})^\perp\), coinciding identically with the lift of the canonical operator \(\Sigma_s^{(N)}(t)\) computed solely from the restrictions of \(K\), \(A_x\), \(A_y\), and \(Q\) to \(\cH_{L_x,L_y}^{(N)}\).

In an orthonormal eigenbasis \(\{\phi_i\}\) of \(K(t)\) with eigenvalues \(E_i\) ordered so that \(Q(t) = \sum_i \chi_{\mathrm{occ}}(i)\, |\phi_i\rangle\langle\phi_i|\), direct time integration yields
\[
  \bigl\langle \phi_i,\, J_s(A)\phi_j \bigr\rangle = \frac{A_{ij}}{s + \ii(E_i - E_j)}.
\]
Evaluating the diagonal matrix elements of \([A_x, J_s(A_y)] - [A_y, J_s(A_x)]\) on the occupied basis vectors cancels the imaginary parts and combines the two signs of \(E_j - E_i\) into the Lorentzian denominator \(((E_j - E_i)^2 + s^2)^{-1}\), yielding
\[
  \bigl\langle \phi_i,\, \Sigma_s(t)\phi_i \bigr\rangle
  = \frac{2\pi}{\ii} \sum_j \chi_{\mathrm{occ}}(i)\,
    \frac{(A_x)_{ij}(A_y)_{ji} - (A_y)_{ij}(A_x)_{ji}}{(E_j - E_i)^2 + s^2}.
\]
Averaging over the \(q\) occupied eigenstates gives~\eqref{eq:intro-trace-id}, proving Theorem~\ref{thm:main-structural}(2) for both fermions (\(q = 3\)) and hard-core bosons (\(q = 2\)) at every \(s > 0\). Importantly, for any fixed \(s > 0\), the summand in~\eqref{eq:rate-sum} is antisymmetric under \(i \leftrightarrow j\) on the occupied block \(\chi_{\mathrm{occ}}(i) = \chi_{\mathrm{occ}}(j) = 1\); thus all intracluster transitions cancel identically in the normalized trace \(\sigma_s(t) = q^{-1}\Tr(\Sigma_s(t))\), whereas they can contribute to individual-state expectation values (both diagonal and off-diagonal matrix elements of the operator \(\Sigma_s(t)\)).

\subsection{Seam-threaded twist derivatives and exponential curvature flatness}\label{subsec:pointwise}

Whereas locality suppresses twist dependence for a unique gapped ground state~\cite{Bachmann2018,Watanabe2018}, here the occupied multiplet has rank \(q \in \{2,3\}\) with exponentially small splitting. When \(4R < m = \min(L_x, L_y)\) and \(W \in \mathcal{T}_\alpha(r, \epsilon)\) is a physical charge-threaded perturbation~\eqref{eq:twisted-change}, the entire fixed-range Hamiltonian \(K(t) = K_R(t) + W(t)\) (or \(K_R^{\mathrm{B}}(t) + W(t)\)) takes the unified seam-threaded form
\begin{equation}\label{eq:unified-seam}
  K(t) = \sum_{x \in \Lambda_{L_x,L_y}} U_{\mathrm{seam}}(x; t)^\dagger\, \widetilde{Y}_x\, U_{\mathrm{seam}}(x; t),
\end{equation}
where each cell term \(\widetilde{Y}_x\) is self-adjoint, charge-conserving, supported inside a fixed disk of radius \(D = \max(1, 2R, r)\) independent of \(L_x\) and \(L_y\), and bounded in norm by a volume-independent local cost \(\nu_{\mathrm{loc}}(R, \mu, \epsilon)\). When \(2D < m\), differentiating~\eqref{eq:unified-seam} with respect to \(t_x\) or \(t_y\) produces local currents \(A_x(t), A_y(t)\) whose nonzero cell terms have their centers within coordinate distance \(D\) of the vertical \(x\)-seam and horizontal \(y\)-seam, respectively, so their full operator supports lie within coordinate distance \(2D\) of the corresponding seams (Figure~\ref{fig:response}(b)).

To control the compressed Berry curvature operator \(B(t) = (2\pi/\ii)\, Q(t)[\partial_x Q(t), \partial_y Q(t)] Q(t)\) at every twist \(t \in \R^2\):
\begin{enumerate}
  \item \emph{Iterated-mean representation of \(\partial_d Q\).} Using an iterated finite-time averaging generator \(\mathcal{D}_n(A_d)\) built from the localized current \(A_d(t)\) and the uniform level separation \(E_{q+1} - E_q \ge \mu d - \eta \ge \frac{127}{128}\mu d\), we satisfy the operator-norm bound \(\norm{\mathcal{D}_n(A_d)} \le n(16/\delta)\norm{A_d}\) and approximate \(\partial_d Q(t) \approx \ii[\mathcal{D}_n(A_d(t)), Q(t)]\) up to an error decaying exponentially in \(m\).
  \item \emph{Localized seam-commutator compression.} Approximating the seam generators locally around the single intersection of the vertical \(x\)-seam and horizontal \(y\)-seam and compressing their commutator \(Q[\mathcal{D}_n(A_x), \mathcal{D}_n(A_y)]Q\) reduces \(B(t)\) to a localized operator compressed onto \(\operatorname{ran} Q(t)\). Intermediate estimates permit polynomial-in-volume norm factors (of order \(600 M^8 \epsilon\) with \(M = C m^4\)), which are absorbed into the exponential decay in \(m\).
  \item \emph{Scalar reduction and twist-variation control.} Applying the exponential local indistinguishability bound~\eqref{eq:fermion-blind} on disks of radius \(\rho m\) to the localized seam-intersection approximation shows that \(B(t)\) is exponentially close in operator norm to the scalar multiple \(\sigma_{\mathrm{eq}}(t) Q(t)\). In parallel, combining local approximation, insensitivity to distant perturbations, local gauge transformations, and local indistinguishability bounds the twist variation \(\abs{\sigma_{\mathrm{eq}}(t) - \sigma_{\mathrm{eq}}(t')}\) across the entire twist torus \([0,2\pi]^2\) by an exponentially small error in \(m\).
  \item \emph{Pinning to the exact twist average.} Since \((2\pi)^{-2}\int_{[0,2\pi]^2} \sigma_{\mathrm{eq}}(t)\,\dd t = \nu \in \{1/3, 1/2\}\) holds identically in every large box, the exponential oscillation bound pins both \(\abs{\sigma_{\mathrm{eq}}(t) - \nu} \le \ee^{-am}\) and \(\norm{B(t) - \nu Q(t)} \le \ee^{-am}\) uniformly for all \(t \in \R^2\).
\end{enumerate}

\subsection{Finite switching rates and the coherent operator bound}\label{subsec:coherent}

In the spirit of volume-uniform adiabatic linear-response bounds for extended gapped systems~\cite{BachmannDeRoeckFraas2018}, comparing the finite-rate operator \(\Sigma_s(t)\) against the compressed Berry curvature \(B(t)\) requires controlling both interband transitions (across the uniform level separation \(E_{q+1} - E_q \ge \mu d - \eta \ge \frac{127}{128}\mu d\)) and splitting-dependent intracluster and off-diagonal interband remainders governed by the cluster half-width \(\eta = \ee^{-bm}\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.96cm,y=0.98cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.30,0.95) rectangle (7.90,5.75);

  \draw[fciblue,line width=1.25pt]
    (1.30,{0.95+(-6.0+6.5)*0.685714}) -- (7.90,{0.95+(0.0+6.5)*0.685714});
  \foreach \u in {-2.6, -1.8, -1.0, -0.3} {
    \pgfmathsetmacro{\px}{7.90 + 2.20*\u}
    \pgfmathsetmacro{\py}{0.95 + (2*\u + 6.5)*0.685714}
    \fill[fciblue] (\px,\py) circle (1.5pt);
  }

  \draw[fcipurple,densely dashed,line width=1.15pt]
    plot coordinates {
      (1.3000,4.0357) (1.4100,3.9672) (1.5200,3.8986) (1.6300,3.8301) (1.7400,3.7616) (1.8500,3.6932)
      (1.9600,3.6248) (2.0700,3.5565) (2.1800,3.4883) (2.2900,3.4204) (2.4000,3.3530) (2.5100,3.2861)
      (2.6200,3.2202) (2.7300,3.1559) (2.8400,3.0939) (2.9500,3.0355) (3.0600,2.9824) (3.1700,2.9367)
      (3.2800,2.9012) (3.3900,2.8785) (3.5000,2.8707) (3.6100,2.8785) (3.7200,2.9012) (3.8300,2.9367)
      (3.9400,2.9824) (4.0500,3.0355) (4.1600,3.0939) (4.2700,3.1559) (4.3800,3.2202) (4.4900,3.2861)
      (4.6000,3.3530) (4.7100,3.4204) (4.8200,3.4883) (4.9300,3.5565) (5.0400,3.6248) (5.1500,3.6932)
      (5.2600,3.7616) (5.3700,3.8301) (5.4800,3.8986) (5.5900,3.9672) (5.7000,4.0357) (5.8100,4.1043)
      (5.9200,4.1729) (6.0300,4.2414) (6.1400,4.3100) (6.2500,4.3786) (6.3600,4.4471) (6.4700,4.5157)
      (6.5800,4.5843) (6.6900,4.6529) (6.8000,4.7214) (6.9100,4.7900) (7.0200,4.8586) (7.1300,4.9271)
      (7.2400,4.9957) (7.3500,5.0643) (7.4600,5.1329) (7.5700,5.2014) (7.6800,5.2700) (7.7900,5.3386)
      (7.9000,5.4071)
    };

  \draw[fciorange,dash dot,line width=1.15pt]
    plot coordinates {
      (2.9500,5.7500) (3.0600,5.6814) (3.1700,5.6129) (3.2800,5.5443) (3.3900,5.4757) (3.5000,5.4072)
      (3.6100,5.3386) (3.7200,5.2701) (3.8300,5.2015) (3.9400,5.1330) (4.0500,5.0646) (4.1600,4.9962)
      (4.2700,4.9279) (4.3800,4.8598) (4.4900,4.7919) (4.6000,4.7244) (4.7100,4.6575) (4.8200,4.5917)
      (4.9300,4.5273) (5.0400,4.4654) (5.1500,4.4070) (5.2600,4.3538) (5.3700,4.3082) (5.4800,4.2727)
      (5.5900,4.2500) (5.7000,4.2421) (5.8100,4.2500) (5.9200,4.2727) (6.0300,4.3082) (6.1400,4.3538)
      (6.2500,4.4070) (6.3600,4.4654) (6.4700,4.5273) (6.5800,4.5917) (6.6900,4.6575) (6.8000,4.7244)
      (6.9100,4.7919) (7.0200,4.8598) (7.1300,4.9279) (7.2400,4.9962) (7.3500,5.0646) (7.4600,5.1330)
      (7.5700,5.2015) (7.6800,5.2701) (7.7900,5.3386) (7.9000,5.4072)
    };

  \pgfmathsetmacro{\mxA}{7.90 + 2.20*(-2.0)}
  \pgfmathsetmacro{\myA}{0.95 + (-3.699 + 6.5)*0.685714}
  \fill[white] (\mxA-0.06,\myA-0.06) rectangle (\mxA+0.06,\myA+0.06);
  \draw[fcipurple,line width=0.8pt] (\mxA-0.06,\myA-0.06) rectangle (\mxA+0.06,\myA+0.06);

  \pgfmathsetmacro{\mxB}{7.90 + 2.20*(-1.0)}
  \pgfmathsetmacro{\myB}{0.95 + (-1.699 + 6.5)*0.685714}
  \fill[fciorange] (\mxB,\myB) circle (2.0pt);

  \draw[fcipurple!75,dotted,line width=0.65pt] (\mxA,0.95) -- (\mxA,\myA);
  \draw[fciorange!75,dotted,line width=0.65pt] (\mxB,0.95) -- (\mxB,\myB);

  \node[anchor=east,font=\fontsize{6.0pt}{6.8pt}\selectfont,text=fcipurple] at (\mxA-0.08,1.38)
    {\(s_* = \zeta^{1/4}\)};

  \node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (1.45,5.60) {(a)};

  \node[anchor=west,font=\fontsize{6.1pt}{7.0pt}\selectfont,text=subgray,align=left] at (1.50,4.85)
    {Small-\(s\) bound\\[-1pt]regime (\(\zeta/s^2\))};
  \node[anchor=east,font=\fontsize{6.1pt}{7.0pt}\selectfont,text=subgray,align=right] at (7.74,3.82)
    {Adiabatic\\[-1pt]bound (\(s^2\))};

  \draw[fciblue,line width=1.2pt] (4.45,2.22) -- (4.92,2.22);
  \fill[fciblue] (4.685,2.22) circle (1.4pt);
  \node[anchor=west,font=\fontsize{6.1pt}{7.0pt}\selectfont,text=fciblue] at (4.98,2.22)
    {Trace bound \(s^2\)};

  \draw[fcipurple,densely dashed,line width=1.1pt] (4.45,1.76) -- (4.92,1.76);
  \fill[white] (4.63,1.705) rectangle (4.74,1.815);
  \draw[fcipurple,line width=0.65pt] (4.63,1.705) rectangle (4.74,1.815);
  \node[anchor=west,font=\fontsize{6.1pt}{7.0pt}\selectfont,text=fcipurple] at (4.98,1.76)
    {\(\zeta = 10^{-8}\)};

  \draw[fciorange,dash dot,line width=1.1pt] (4.45,1.30) -- (4.92,1.30);
  \fill[fciorange] (4.685,1.30) circle (1.5pt);
  \node[anchor=west,font=\fontsize{6.1pt}{7.0pt}\selectfont,text=fciorange] at (4.98,1.30)
    {\(\zeta = 10^{-4}\)};
\end{scope}

\draw[black,line width=0.7pt] (1.30,0.95) rectangle (7.90,5.75);
\foreach \u/\lbl in {-3/{10^{-3}}, -2/{10^{-2}}, -1/{10^{-1}}, 0/{1}} {
  \pgfmathsetmacro{\tx}{7.90 + 2.20*\u}
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.75) -- (\tx,5.62);
  \node[below=2pt,font=\scriptsize] at (\tx,0.95) {\(\lbl\)};
}
\foreach \u in {-2.5, -1.5, -0.5} {
  \pgfmathsetmacro{\tx}{7.90 + 2.20*\u}
  \draw[black,line width=0.45pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.45pt] (\tx,5.75) -- (\tx,5.68);
}
\foreach \v/\lbl in {-6/{10^{-6}}, -4/{10^{-4}}, -2/{10^{-2}}, 0/{1}} {
  \pgfmathsetmacro{\ty}{0.95 + (\v + 6.5)*0.685714}
  \draw[black,line width=0.6pt] (1.30,\ty) -- (1.42,\ty);
  \draw[black,line width=0.6pt] (7.90,\ty) -- (7.78,\ty);
  \node[left=2pt,font=\scriptsize] at (1.30,\ty) {\(\lbl\)};
}
\foreach \v in {-5, -3, -1} {
  \pgfmathsetmacro{\ty}{0.95 + (\v + 6.5)*0.685714}
  \draw[black,line width=0.45pt] (1.30,\ty) -- (1.36,\ty);
  \draw[black,line width=0.45pt] (7.90,\ty) -- (7.84,\ty);
}
\node[font=\footnotesize] at (4.60,0.34) {Switching rate \(s\) (log scale)};
\node[rotate=90,font=\footnotesize] at (0.20,3.35) {Scaled error envelope (log scale)};

\node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (8.50,5.72) {(b)};
\node[anchor=west,font=\scriptsize,text=black] at (9.08,5.60)
  {Torus seams and cut-intersection locality};

\begin{scope}
  \fill[fcibluefill!85] (11.85,3.15) circle (1.02);
  \draw[fciblue,densely dotted,line width=0.7pt] (11.85,3.15) circle (1.02);

  \draw[black,line width=0.8pt] (9.35,1.35) rectangle (14.35,4.95);
  \draw[black,->,line width=0.65pt] (10.55,1.35) -- (10.75,1.35);
  \draw[black,->,line width=0.65pt] (10.55,4.95) -- (10.75,4.95);
  \draw[black,->,line width=0.65pt] (9.35,2.25) -- (9.35,2.45);
  \draw[black,->,line width=0.65pt] (14.35,2.25) -- (14.35,2.45);

  \draw[fciblue,line width=1.35pt] (11.85,1.35) -- (11.85,4.95);
  \node[anchor=south,font=\scriptsize,text=fciblue] at (11.85,4.98)
    {\(x\)-seam (\(t_x,\, A_x\))};

  \draw[fcipurple,densely dashed,line width=1.35pt] (9.35,3.15) -- (14.35,3.15);
  \node[anchor=west,font=\scriptsize,text=fcipurple,align=left] at (14.42,3.15)
    {\(y\)-seam\\[-1pt](\(t_y,\, A_y\))};

  \fill[fciorange] (11.85,3.15) circle (2.5pt);

  \fill[fciamberfill,fill opacity=0.75] (11.45,4.28) circle (0.44);
  \draw[fciorange,line width=0.8pt] (11.45,4.28) circle (0.44);
  \fill[fciorange] (11.45,4.28) circle (1.4pt);
  \node[anchor=east,font=\fontsize{6.2pt}{7.0pt}\selectfont,text=fciorange,align=right] at (10.88,4.34)
    {Cell \(Y_x\)\\[-1pt]radius \(r\)};

  \node[anchor=west,font=\fontsize{6.1pt}{7.0pt}\selectfont,text=fciblue,align=left] at (9.48,1.72)
    {Localized seam\\[-1pt]commutator};
  \draw[fciblue,->,line width=0.6pt] (10.80,1.98) -- (11.30,2.46);

  \node[below=2pt,font=\scriptsize,text=subgray] at (11.85,1.32)
    {\(L_x\) cells (period \(L_x\))};
  \node[rotate=90,above=2pt,font=\scriptsize,text=subgray] at (9.32,3.15)
    {\(L_y\) cells};
\end{scope}

\node[anchor=north,font=\fontsize{6.1pt}{7.0pt}\selectfont,text=black!80] at (11.85,0.86)
  {Unified local form: \(K(t) = \sum_x U_{\mathrm{seam}}(x;t)^\dagger \widetilde{Y}_x U_{\mathrm{seam}}(x;t)\)};
\end{tikzpicture}
\caption{Finite-switching-rate Hall response upper bounds and seam-intersection locality.
\textbf{(a)} Quantitative log--log plot of the proved scaled upper-bound envelopes from Theorems~\ref{thm:main-fermion} and~\ref{thm:main-boson} as functions of the switching rate \(s \in (0, 1]\) (setting the volume-uniform prefactor \(C = 1\)). The equal-weight trace error is bounded above by \(s^2\) uniformly down to \(s \downarrow 0\) (solid blue, circles), because intracluster transitions cancel identically by antisymmetry. For arbitrary coherent superpositions in the occupied multiplet, the operator upper-bound envelope \(s^2 + \zeta/s^2\) (\(\zeta = \ee^{-am}\)) is plotted at \(\zeta = 10^{-4}\) (dash-dot vermilion) and \(\zeta = 10^{-8}\) (dashed purple), showing the trade-off between the adiabatic bound \(s^2\) and the small-\(s\) bound \(\zeta/s^2\), minimized at the balanced rate \(s_* = \zeta^{1/4} = \ee^{-am/4}\).
\textbf{(b)} Periodic \(L_x \times L_y\) torus showing the vertical \(x\)-seam and horizontal \(y\)-seam where the physical twist unitary \(U_{\mathrm{seam}}(x; t)\) couples charge-conserving cell terms \(\widetilde{Y}_x\) (including perturbations \(Y_x\) of radius \(r\)). The nonzero current cell terms of \(A_x, A_y\) have centers within distance \(D\) (and full supports within distance \(2D\)) of their respective seams, so the localized seam-commutator approximation concentrates around the single seam intersection (shaded disk), yielding volume-uniform response prefactors \(C\) and exponential curvature flatness.}
\label{fig:response}
\end{figure}

For finite switching rates, summing the square-root Lieb--Robinson commutator decay \(\ee^{-\ell\sqrt{\operatorname{sep}(x,y)/2}}\ee^{\kappa\sqrt{\abs{u}}}\) along the crossing \(x\)- and \(y\)-seams yields a volume-uniform dynamical commutator bound
\begin{equation}\label{eq:seam-dyn}
  \bigl\lVert \bigl[A_x(t),\, \ee^{-\ii u K(t)} A_y(t) \ee^{\ii u K(t)}\bigr] \bigr\rVert
  \le C_{\mathrm{dyn}}\, \ee^{\kappa \sqrt{\abs{u}}},
\end{equation}
with constants independent of \(L_x\) and \(L_y\) (depending only on the fixed hopping range \(R\), perturbation radius \(r\), and local cost \(\nu_{\mathrm{loc}}\)). How this bound combines with the uniform level separation \(E_{q+1} - E_q \ge \mu d - \eta \ge \frac{127}{128}\mu d\) differs sharply between the equal-weight trace and the full coherent operator:
\begin{itemize}
  \item \emph{Equal-weight trace (\(\sigma_s(t)\)):} In the trace \(\sigma_s(t) = q^{-1}\Tr(\Sigma_s(t))\), all intracluster transitions and all off-diagonal occupied-block coherence terms cancel identically for every \(s > 0\), leaving purely diagonal interband Lorentzian terms \(((E_j - E_i)^2 + s^2)^{-1}\). Combining the low-rate expansion around \(s = 0\) (controlled uniformly in volume by~\eqref{eq:seam-dyn} and the level separation \(\ge \frac{127}{128}\mu d\)) with a separate volume-uniform high-rate bound yields \(\abs{\sigma_s(t) - \sigma_{\mathrm{eq}}(t)} \le C s^2\) uniformly for \emph{all} \(s > 0\).
  \item \emph{Coherent operator (\(\Sigma_s(t)\)):} For an arbitrary coherent superposition \(\psi = Q(t)\psi\), both intracluster contributions and interband off-diagonal matrix elements between distinct occupied levels (\(E_i \neq E_k\)) retain splitting-dependent commutator remainders proportional to \(\eta = \ee^{-bm}\). Approximating the compressed currents \(Q A_d Q\) by scalars on the occupied block (via exponential local indistinguishability) together with~\eqref{eq:seam-dyn} and the pointwise curvature error \(\zeta_0\) controls both intracluster (\(\propto \eta M^6/s^2\)) and interband coherence remainders (of order \((4\eta M^2/s + 16\eta M^4)/(2s) + 4\eta M^5 + s^2(2 C y^4 + 4\eta M^6)\)), where \(M\) is an intermediate polynomial-in-volume current-norm bound. Absorbing the polynomial factors \(M^k\) into the exponential decay of \(\eta = \ee^{-bm}\) by passing to a smaller exponent \(a \in (0, b)\) produces
  \begin{equation}\label{eq:coherent-bound}
    \norm{\Sigma_s(t) - \nu Q(t)} \le C\left(s^2 + \frac{\zeta}{s^2}\right)
    \qquad (\forall\, s \in (0, 1]),
  \end{equation}
  with \(\zeta = \ee^{-am}\), where \(\nu = 1/3\) for fermions (Theorem~\ref{thm:main-fermion}) and \(\nu = 1/2\) for hard-core bosons (Theorem~\ref{thm:main-boson}).
\end{itemize}

\paragraph{Simultaneous thermodynamic and adiabatic limit.}
Minimizing the right-hand side of~\eqref{eq:coherent-bound} over \(s \in (0, 1]\) balances \(s^2 = \zeta/s^2\) at the optimal rate \(s_* = \zeta^{1/4} = \ee^{-am/4}\) (Figure~\ref{fig:response}(a)), where \(C(s_*^2 + \zeta/s_*^2) = 2C\ee^{-am/2} \le \ee^{-am/4} = s_*\) for all sufficiently large \(m\). Specializing Theorems~\ref{thm:main-fermion} and~\ref{thm:main-boson} to unperturbed (\(W = 0\)) square tori with aspect bound \(\kappa = 1\) and \(L_x = L_y = L\) with \(L = 3(j+1)\), \(N = 3(j+1)^2\) (fermions) or \(L_x = L_y = L\) with \(L = 2(j+1)\), \(N = 2(j+1)^2\) (hard-core bosons) fixes a single finite hopping range \(R\) and gives an explicit exponentially decreasing switching rate \(s_j = \ee^{-a' L}\) (\(a' = a/4\)) satisfying \(\norm{\Sigma_{s_j}(t) - \nu Q(t)} \le s_j\) at every twist \(t \in \R^2\) for all \(j \ge j_0\).

\section{Discussion}\label{sec:discussion}

We have established unconditional volume-uniform spectral gaps, local perturbation stability, exponential ground-state splitting and local indistinguishability, many-body Chern number \(1\), exponential pointwise curvature flatness, and quantitative finite-switching-rate coherent Hall response for two explicit unprojected, zero-field, fixed-finite-range two-orbital fractional Chern insulator models: spinless fermions at \(\nu = 1/3\) with a single on-site inter-orbital repulsion, and hard-core bosons at \(\nu = 1/2\) with hopping alone.

\subsection{Theoretical significance}\label{subsec:theory-sig}

Three physical conclusions stand out directly from the structure of the proof:
\begin{enumerate}
  \item \emph{Robustness against band mixing and hopping truncation.} A persistent concern in fractional Chern insulator theory is whether exact model wavefunctions constructed inside a projected, infinite-range ideal Chern band survive once the upper bands are reinstated and real-space hopping is truncated to a fixed finite range. Theorems~\ref{thm:main-fermion} and~\ref{thm:main-boson} show rigorously that neither infinite-range hopping nor flat-band projection is essential: an open phase of fixed-range, unprojected two-orbital Hamiltonians retains the uniform gap, topological degeneracy, and fractionally quantized Hall response.
  \item \emph{Hopping-only bosonic fractional Chern insulator.} In the hard-core boson model at \(\nu = 1/2\), no density-density interaction beyond the local two-level hard-core constraint \(n_{x,\alpha} \in \{0,1\}\) is needed at zero perturbation, as in the numerical models of Wang et al.~\cite{Wang2011}. The interplay between the hard-core exclusion on two orbitals per cell and fixed-range chiral hopping suffices to open a volume-uniform many-body gap and stabilize a \(\nu = 1/2\) Laughlin-like doublet.
  \item \emph{Order of limits in finite-rate Hall transport.} The separation between the equal-weight trace bound \(C s^2\) (valid for all \(s > 0\)) and the coherent operator bound \(C(s^2 + \ee^{-am}/s^2)\) (Figure~\ref{fig:response}(a)) sharpens a subtle physical point on finite tori: because finite-range perturbations can lift the exact parent degeneracy by up to \(2\ee^{-bm}\), taking \(s \downarrow 0\) at fixed finite volume yields exact twist-averaged quantization (and exponential pointwise accuracy \(\abs{\sigma_{\mathrm{eq}}(t) - \nu} \le \ee^{-am}\)) for the equal-weight trace while leaving individual coherent superpositions unconstrained by our bound, whereas keeping \(\ee^{-am/2} \ll s \ll 1\) while letting \(m \to \infty\) and \(s \downarrow 0\) simultaneously (for instance at \(s = \ee^{-am/4}\)) guarantees fractional quantization for every coherent superposition in the ground multiplet.
\end{enumerate}

\needspace{5\baselineskip}
\subsection{Experimental context and open problems}\label{subsec:open}

From an experimental standpoint, both models mirror key features of current zero-field FCI platforms. Two-dimensional moir\'e materials such as twisted \(\mathrm{MoTe}_2\) bilayers~\cite{Cai2023,Zeng2023,Park2023} and rhombohedral multilayer graphene~\cite{Lu2024} realize fermionic zero-field fractional quantum anomalous Hall states in bands with finite bandwidth, finite band gaps to remote bands, and screened short-range Coulomb interactions. On the bosonic side, ultracold atoms in optical lattices have realized chiral hopping with synthetic flux~\cite{Aidelsburger2013,Miyake2013} and a two-boson fractional quantum Hall state~\cite{Leonard2023}, Rydberg-atom arrays have demonstrated density-dependent Peierls phases producing chiral motion~\cite{Lienhard2020}, and superconducting-qubit circuits have combined photon blockade (an effective hard-core constraint) with programmable hopping phases to realize a photonic fractional quantum Hall state~\cite{Wang2024}. The stability across a volume-independent open ball of local charge-conserving perturbations shows that fine-tuned ideal band geometry is not required in the thermodynamic limit, and the coherent finite-rate scaling window \(\ee^{-am/2} \ll s \ll 1\) quantifies how switching time scales with system size in finite-size transport and adiabatic flux-insertion experiments.

Several natural mathematical-physics problems remain open:
\begin{enumerate}
  \item \emph{Quantitative phase boundaries and minimal hopping range.} The positive constants \(\mu_0, d, \rho, b, a, R_0, \epsilon, C\) in Theorems~\ref{thm:main-fermion} and~\ref{thm:main-boson} are existential. Obtaining explicit, moderate numerical values for the minimal range \(R_0\) (for example nearest- or next-nearest-neighbor hopping) and explicit gap floors \(\mu d\) remains an attractive quantitative challenge.
  \item \emph{Higher fractions, higher Chern numbers, and non-Abelian phases.} Extending the integer contact-certificate and dissipative-cooling framework to \(\nu = 1/5\) Laughlin states, composite-fermion Jain fractions~\cite{Jain1989} such as \(\nu = 2/5\), higher-Chern-number bands (\(\abs{C} \ge 2\)), or non-Abelian Moore--Read states~\cite{MooreRead1991} in unprojected finite-range models is entirely open.
  \item \emph{Disorder, open boundaries, and finite temperature.} Incorporating quenched disorder (to model realistic Hall plateaus across a mobility gap), establishing rigorous chiral edge modes on finite cylinders with open boundaries, and bounding finite-temperature corrections to the Hall conductance in unprojected FCIs are important directions for future work.
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

All 27 public comparison theorems underlying Theorems~\ref{thm:main-fermion}--\ref{thm:main-parent}, Propositions~\ref{prop:fermion-frame}--\ref{prop:relative}, Lemma~\ref{lem:parent-bound}, and Corollary~\ref{cor:log-hall} have been formally proved from first principles in Lean~4.36.0~\cite{Lean4} over Mathlib~v4.36.0~\cite{Mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the standalone Apache-2.0 repository \code{fci-gap-lean} (revision \code{a88da5a}, \url{https://github.com/takkyu2/fci-gap-lean}; Zenodo v1.0.0 DOI: \url{https://doi.org/10.5281/zenodo.25667890}). No theorem from the mathematical-physics literature is assumed as an axiom, and no floating-point calculation or external solver verdict is trusted: Python scripts (\code{scripts/generate.py}, \code{scripts/four.py}, \code{scripts/bose.py}) emit candidate integer tables from \code{inputs/witness.json} and \code{inputs/boson_witness.json}, and Lean independently verifies every integer inequality by kernel reduction (\code{decide +kernel}).

\needspace{5\baselineskip}
\subsection{Repository structure and declaration concordance}\label{subsec:concordance}

The standalone repository comprises 1,553 regular files totaling 5,423,878 bytes (5.17~MiB, well below the 500~MiB Palomar Registry checkout limit), including 1,522 Lean source files (every file beginning with a \code{module} header and obeying the 10,000-line cap): \code{Challenge.lean} (991 physical lines, 58,477 bytes, importing only 16 pinned \code{Mathlib.*} submodules), \code{Solution.lean}, \code{Axioms.lean}, \code{scripts/Interface.lean}, and 1,518 proof modules under \code{FCI/} (893 fermionic core modules, 34 fermionic certificate modules under \code{FCI/Cert/}, and 591 hard-core boson modules across \code{FCI/Bose/} and its 11 subdirectories). The only \code{sorry} placeholders anywhere in the repository are the 27 intentional target slots in \code{Challenge.lean}. \code{Solution.lean} imports no part of \code{Challenge.lean}, contains zero \code{sorry}, zero \code{admit}, zero custom \code{axiom}, and zero \code{native_decide}, and depends exclusively on Lean's three standard axioms \code{[propext, Classical.choice, Quot.sound]}.

Tables~\ref{tab:concordance-a} and~\ref{tab:concordance-b} map all 27 public comparison targets in \code{Challenge.lean} / \code{Solution.lean} (in exact \code{comparator.json} order) to the results of this paper (where the torus side lengths \(L_x, L_y\) are denoted \code{L}, \code{H} in the Lean source), and Table~\ref{tab:module-map} maps the internal definitions and proof stages of Sections~\ref{sec:models}--\ref{sec:response} to their underlying Lean modules and declarations.

\begin{table}[htbp]
\centering\footnotesize
\caption{Declaration concordance (Part~I: targets 1--16 in \code{Challenge.lean} / \code{Solution.lean}, in exact \code{comparator.json} order).}
\label{tab:concordance-a}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{4.85cm}>{\raggedright\arraybackslash}p{2.35cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean target & Paper result & Proof file and summary \\
\midrule
1 & \code{FCI.Cert.contact_certificate} & Thm.~\ref{thm:fermion-cert} & \code{Solution.lean}: 18-row 3- and 4-body integer positivity (\(d \le 26\)) \\
2 & \code{FCI.Box.finite_spectrum} & Prop.~\ref{prop:fixed-box}(1) & \code{FCI/Spectrum.lean}: fixed-box fermion triplet gap under global perturbations \\
3 & \code{FCI.Box.exact_spectrum} & Prop.~\ref{prop:fixed-box}(1) & \code{FCI/Spectrum.lean}: exact zero-energy fermion triplet and positive gap \\
4 & \code{FCI.Box.parent_chern} & \S\ref{subsec:fixed-chern} & \code{FCI/Chern.lean}: smooth rank-3 projector, Chern number \(1\), average \(1/3\) \\
5 & \code{FCI.Box.parent_hall} & \S\ref{subsec:fixed-chern} & \code{FCI/DC.lean}: zero-rate Kubo limit and exact twist average \(1/3\) \\
6 & \code{FCI.Box.local_tail} & Prop.~\ref{prop:local-tail} & \code{FCI/Endpoint.lean}: exponential hopping decay and global cutoff bound \\
7 & \code{FCI.Box.finite_range} & \S\ref{subsec:fourier-tail} & \code{FCI/FiniteRange.lean}: fixed-box interpolation to finite hopping range \\
8 & \code{FCI.Box.truncated_hall} & \S\ref{subsec:fourier-tail} & \code{FCI/Endpoint.lean}: fixed-box finite-range fermion Hall response (\(W = 0\)) \\
9 & \code{FCI.Box.finite_hall} & \S\ref{subsec:fourier-tail} & \code{FCI/BandDC.lean}: fixed-box finite-range path with global perturbations \\
10 & \code{FCI.Box.uniform_sampling} & Thm.~\ref{thm:uniform-sampling} & \code{FCI/Uniform.lean}: volume- and twist-uniform finite-density sampling \\
11 & \code{FCI.Box.uniform_parent_hall} & Thm.~\ref{thm:main-parent}(2) & \code{FCI/Uniform.lean}: volume-uniform fermion parent gap and Hall average \\
12 & \code{FCI.Box.logarithmic_hall} & Cor.~\ref{cor:log-hall} & \code{FCI/Uniform.lean}: uniform gap and Hall response at logarithmic range \\
13 & \code{FCI.Box.parent_}\allowbreak\code{indistinguishable} & Thm.~\ref{thm:parent-blind} & \code{FCI/ParentBlind.lean}: exponential local indistinguishability of parent \\
14 & \code{FCI.Box.fixed_gap} & \S\ref{subsec:fixed-range} & \code{FCI/Unprojected.lean}: fixed hopping range gap and local perturbation ball \\
15 & \code{FCI.Box.fixed_hall} & \S\ref{subsec:fixed-range} & \code{FCI/FixedHall.lean}: fixed-range Chern number \(1\) and DC average \(1/3\) \\
16 & \code{FCI.Box.exponential_hall} & Thm.~\ref{thm:main-structural}(3) & \code{FCI/ExponentialHall.lean}: full interpolation with exponential precision \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\footnotesize
\caption{Declaration concordance (Part~II: targets 17--27 in \code{Challenge.lean} / \code{Solution.lean}, in exact \code{comparator.json} order).}
\label{tab:concordance-b}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{4.85cm}>{\raggedright\arraybackslash}p{2.35cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean target & Paper result & Proof file and summary \\
\midrule
17 & \code{FCI.Box.local_threading} & Thm.~\ref{thm:main-structural}(1) & \code{FCI/PointwiseHall.lean}: full zero-twist ball recovery via seam threading \\
18 & \code{FCI.Box.pointwise_hall} & Thm.~\ref{thm:main-fermion}(3) & \code{FCI/PointwiseHall.lean}: exponential pointwise curvature flatness \\
19 & \code{FCI.Box.charge_response} & Thm.~\ref{thm:main-structural}(2) & \code{FCI/ChargeResponse.lean}: exact canonical lift and trace identity (\(s > 0\)) \\
20 & \code{FCI.Box.coherent_hall} & Thm.~\ref{thm:main-fermion} & \code{FCI/CoherentHall.lean}: flagship fermion fixed-range coherent response \\
21 & \code{FCI.Box.square_samples} & Thm.~\ref{thm:main-fermion} & \code{FCI/SquareSamples.lean}: unperturbed square-torus joint limit (\(s_j = \ee^{-a'L}\)) \\
22 & \code{FCI.Bose.parent_hall} & Prop.~\ref{prop:fixed-box}(2), \S\ref{subsec:fixed-chern} & \code{FCI/Bose/Hall.lean}: fixed-box hard-core boson doublet, Chern \(1\), avg \(1/2\) \\
23 & \code{FCI.Bose.uniform_parent_hall} & Thm.~\ref{thm:main-parent}(2) & \code{FCI/Bose/UniformHall.lean}: volume-uniform hard-core boson parent gap \\
24 & \code{FCI.Bose.Spin.Response.}\allowbreak\code{local_threading} & Thm.~\ref{thm:main-structural}(1) & \code{FCI/Bose/Spin/Pointwise.lean}: full zero-twist spin ball recovery \\
25 & \code{FCI.Bose.Spin.Response.}\allowbreak\code{charge_response} & Thm.~\ref{thm:main-structural}(2) & \code{FCI/Bose/Spin/PairTrace.lean}: bosonic canonical lift and trace identity \\
26 & \code{FCI.Bose.Spin.Response.}\allowbreak\code{coherent_hall} & Thm.~\ref{thm:main-boson} & \code{FCI/Bose/Spin/Coherent.lean}: flagship hard-core boson coherent response \\
27 & \code{FCI.Bose.Spin.Response.}\allowbreak\code{square_samples} & Thm.~\ref{thm:main-boson} & \code{FCI/Bose/Spin/Square.lean}: unperturbed bosonic square-torus joint limit \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\footnotesize
\caption{Section-by-section correspondence between main-text constructions (Sections~\ref{sec:models}--\ref{sec:response}) and internal Lean modules in \code{fci-gap-lean}.}
\label{tab:module-map}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{4.05cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Mathematical component & Primary Lean modules and declarations \\
\midrule
\S\ref{subsec:fermion-frame} & Fermion Bloch frame, \(F\) bounds, Jensen rank-1 & \code{FCI/FrameCore}, \code{FrameTail}, \code{Frame} (\code{uniform}), \code{HalfZero} (\code{half_zero}), \code{Rank} (\code{G_det}), \code{Bloch} (\code{P_proj}, \code{rank_one}, \code{h_lower}) \\
\S\ref{subsec:boson-frame} & Boson Gaussian Gram frame and bounds & \code{FCI/Bose/Overlap}, \code{Shell}, \code{Normalizer} (\code{normalization}), \code{Gram} (\code{gram_det}), \code{Bloch} (\code{band_proj}, \code{kinetic_lower}) \\
\S\ref{subsec:torus-models}--\ref{subsec:local-pert} & Torus folding, truncation, local balls, seam unitaries & \code{Challenge.lean}, \code{FCI/Model}, \code{Cut}, \code{Cutoff}, \code{SeamModel} (\code{reconstruct}, \code{model_terms}), \code{Bose/Short/Symbol}, \code{Bose/Spin/Seam*} \\
\S\ref{sec:parent} & Parent bounds, Vandermonde multiplets, Chern, Kubo & \code{FCI/Parent} (\code{parent_bound}), \code{Triplet} (\code{determinant_ne}, \code{ground_three}), \code{TripletFrame}, \code{Chern}, \code{Kubo}, \code{DC}, \code{Bose/Parent}, \code{Bose/Doublet}, \code{Bose/Chern}, \code{Bose/Hall} \\
\S\ref{subsec:certificates} & Exact integer 3-/4-body contact certificates & \code{FCI/Cert/Base}, \code{Input}, \code{Three}, \code{Four}, \code{D1}--\code{D26}, \code{All}, \code{Retained}; \code{FCI/Tail}; \code{FCI/Bose/Cert/Input}, \code{Form}, \code{Three}, \code{Six}, \code{D0}--\code{D17} \\
\S\ref{subsec:uniform-gaps} & Unnormalized pair removal, finite-density gap & \code{FCI/Conditioned}, \code{Density}, \code{Refill}, \code{ChargeTransfer}, \code{UniformPair}, \code{UniformForm}, \code{Uniform}; \code{FCI/Bose/Canonical/*}, \code{Pour/*}, \code{UniformGap}, \code{UniformHall} \\
\S\ref{subsec:parent-blind}--\ref{subsec:cooling} & Parent indistinguishability, cooling, hole counting & \code{FCI/MeshProof}, \code{Indistinguishable}, \code{ParentBlind}, \code{Bath}, \code{Cooling}, \code{LightCone}, \code{HoleRank}, \code{DenseDemand}, \code{Relative}; \code{FCI/Bose/Net/*}, \code{Cap/*}, \code{Loss/*}, \code{Relax/*}, \code{Arc/*}, \code{Spin/Blind}, \code{Spin/Relative} \\
\S\ref{subsec:fixed-range} & Fixed-range flow and exponential amplification & \code{FCI/TimeFilter}, \code{SpectralFilter}, \code{Ramp}, \code{CarriedBand}, \code{FixedPath}, \code{Unprojected}, \code{MovingHall}, \code{FixedHall}, \code{IteratedMean}, \code{MeanScale}, \code{MeanBlind}, \code{NarrowReadout}, \code{ExponentialHall}; \code{FCI/Bose/Spin/FixedGap}, \code{Narrow}, \code{FixedHall} \\
\S\ref{sec:response} & Seam curvature flatness, finite rate, square tori & \code{FCI/FluxVariation}, \code{FluxControl}, \code{SeamBound}, \code{PointwiseHall}, \code{ChargeResponse}, \code{SwitchRate}, \code{CoherentBound}, \code{CoherentHall}, \code{SquareSamples}; \code{FCI/Bose/Spin/Calibrate}, \code{Pointwise}, \code{PairTrace}, \code{Rates}, \code{Coherent}, \code{Square} \\
\bottomrule
\end{tabularx}
\end{table}

\needspace{5\baselineskip}
\subsection{Linux verification record and fingerprints}\label{subsec:verif-record}

Full mechanical verification of all 27 comparison targets was executed on 2026-12-26 UTC on an \code{x86_64} Linux host inside a cgroup~v2 scope capped at 16~vCPU and 32~GiB RAM (matching Palomar Registry's default \code{palomar-namespace-16x32-v1} runner limits), with Linux \code{bubblewrap} isolation enabled throughout comparison and rendering (recorded in \code{docs/verification/clean27.log}, \code{cache27.log}, and \code{render27.log} of \code{fci-gap-lean}):
\begin{enumerate}
  \item \emph{Offline static audit and certificate reproduction:} \code{scripts/check.py} verified toolchain pins, verbatim Apache-2.0 \code{LICENSE} text, \code{module} headers, line caps, forbidden tokens, and metadata targets; \code{scripts/generate.py --check}, \code{scripts/four.py --check}, and \code{scripts/bose.py --check} reproduced all integer certificate Lean files byte-for-byte in 0.61~s combined.
  \item \emph{Clean build, axiom audit, and constant-map inspection (\code{scripts/interface.sh}):} compiled \code{Solution} and \code{Challenge} from an empty \code{.lake/build} directory (9,783 Lake jobs), verified \code{Axioms.lean} (reporting only \code{propext}, \code{Classical.choice}, and \code{Quot.sound} for all 27 targets), and ran \code{scripts/Interface.lean} across independent environments in 3,475.98~s total script wall time, checking all 1,519 solution modules and 20,732 logical declarations (15,858 theorems and 3,984 definitions), body-for-body equality of all 198 named model declarations, and exact type agreement for all 27 statement slots.
  \item \emph{Sandboxed dual-kernel Lake Comparator replay (\code{scripts/compare.sh}):} verified that the committed \code{comparator.json} omits \code{external_kernels}, configured \code{con-ron --jobs=2 --verified} (Palomar-pinned \code{v4.37.0-rc2} binary, SHA-256 \code{ef724495...}) in an ephemeral config, and ran the comparison script in 1,431.91~s total wall time (1,431.76~s for the inner \code{lake comparator} invocation). Both \code{con-ron} (accepting 81,686 exported declarations at \(+308.63\,\mathrm{s}\)) and Lean's default kernel (accepting at \(+1431.75\,\mathrm{s}\)) independently accepted the identical \code{Solution} export. Total end-to-end verification wall time was 4,911~s (81.85~min, well within the 19,800~s Palomar budget), with cgroup~v2 peak memory 14,857,994,240 bytes (13.84~GiB), maximum single-process RSS 8,447,120~KiB, and zero OOM events.
  \item \emph{Isolated Verso HTML rendering and Palomar static contract:} outside the verification clock, \code{scripts/render.sh} rendered \code{Challenge.lean} via \code{verso-html} inside network-isolated \code{bubblewrap} in 208.76~s and verified all 27 qualified target anchors. Static contract validation against Palomar's \code{PalomarSubmission} validator at commit \code{e6254aed82dfc3bace3b4a7109c2c29a1cca56e8} passed with zero errors (\code{docs/verification/registry.log}).
\end{enumerate}

For the finalized standalone repository \code{fci-gap-lean}, all 1,531 proof-input files (all 1,522 Lean source files, both JSON witness tables, all three certificate generators, the toolchain and Lake manifests, and \code{comparator.json}) remain byte-for-byte identical to the verified Linux run, preserving the Linux-verified proof-input SHA-256 fingerprint alongside the standalone repository's recomputed Lean-source and manifest-input digests:
\[
\begin{aligned}
  \text{\footnotesize Linux-verified proof inputs (1,531):}&\;\; \text{\footnotesize\code{128c3486d606c8da010adf7a0d7b32b0cefe62164c2c5f969c95b4ab1830693a}},\\
  \text{\footnotesize Standalone Lean sources (1,522):}&\;\; \text{\footnotesize\code{829f9a6e6dd6921a61307168a9c5d7f5be47093aabb5b62b12936af891645bc4}},\\
  \text{\footnotesize Standalone manifest inputs (1,544):}&\;\; \text{\footnotesize\code{6b5dbc78a5313b52c1e264889addefaee098b146eb9ecffdc5b34347032029c4}}.
\end{aligned}
\]

\par\smallskip\noindent\emph{Scope of verification.}\enspace
The record above reports local Linux self-assessment rather than hosted Palomar Registry execution or independent human peer review. The English exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification independent of the Lean proof terms.

\end{document}